\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Five-graviton scattering from the rank-three BFSS Hamiltonian},pdfauthor={Bodi Shaibat},
 pdfsubject={Conditional five-point scattering law. Revision 2},
 pdfkeywords={BFSS, matrix theory, graviton scattering, supersymmetry}}
\allowdisplaybreaks[1]

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}

\newcommand{\head}[1]{\par\addvspace{.6\baselineskip}\Needspace{3\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}

\newcommand{\hd}[1]{\Needspace{5\baselineskip}\section{#1}}
\newcommand{\step}[1]{\head{#1.}}
\newcommand{\noteid}[1]{\hyperlink{support-#1}{\textup{#1}}}
\newcommand{\noteref}[2][]{\hyperlink{support-#2}{\textup{[#2#1]}}}
\newtheorem{thm}[theorem]{Theorem}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\SU}{\operatorname{SU}}

\newcommand{\cJ}{\mathcal J}

\newcommand{\ii}{\mathrm i}

\newcommand{\ang}[1]{\langle #1\rangle}

\newcommand{\Sf}{\mathcal S}
\newcommand{\Wa}{\mathfrak D}
\newcommand{\sg}{\mathfrak s}
\newcommand{\bM}{\mathbf M}
\newcommand{\bL}{\mathbf L}

\newcommand{\bS}{\mathbf S}
\newcommand{\bD}{\mathbf D}
\newcommand{\bW}{\mathbf W}
\newcommand{\bE}{\mathbf E}
\newcommand{\cV}{\mathcal V}

\newcommand{\im}{\operatorname{im}}
\newcommand{\cl}{c}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Five-graviton scattering from the rank-three BFSS Hamiltonian}{opening}
\begin{center}
{\LARGE\bfseries Five-graviton scattering from the\\[3pt]rank-three BFSS Hamiltonian\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small\itshape Preprint, revision 2\quad $\cdot$\quad 17 December 2026\par}
\end{center}

\begin{abstract}
We propose a conditional formula for breakup in the massless
$\mathrm{SU}(3)$ BFSS matrix model. On compact positive bands of
scaled energies, the proposed leading term is $k^{27/2}$ times the
normalized eleven-dimensional supergravity tree for arbitrary smooth
angular tests. After subtraction of the resolved pair processes, each
collision leaves nonpolynomial dependence on just one momentum transfer.
We use this restriction and the sixteen supersymmetry identities to
recover low angular modes. A polarization test distinguishes the result
from deformations with the same factorization residues. The argument
assumes threshold, binary scattering and collision estimates.
\end{abstract}
\tableofcontents
\hd{Introduction and main result}
Banks, Fischler, Shenker and Susskind \cite{BFSS} proposed a large-$N$ description of M-theory. Susskind \cite{Su} subsequently proposed a finite-rank interpretation. We consider the five-graviton amplitude at rank three in the breakup channel
\[
                (1,2)\longrightarrow(1,1,1).
\]
The entries count longitudinal momentum units. The incident bound
state has a tail in the region of three separated particles. An outgoing
pair can also have a component along the bound state. Both enter at leading order.

Qi \cite[Theorem~5.1 and Appendix~F]{Qi} obtains the Einstein amplitude
for selected packets. The angular projection removes terms of low
degree in a pair direction, while the support conditions exclude
certain momentum ratios. We ask whether the same comparison holds for
all smooth tests, including those that meet a pair coincidence.
\vfill
\noindent\begin{minipage}{\linewidth}\footnotesize
\emph{Preparation and status.} Bodi Shaibat directed the research.
OpenAI Codex developed the mathematical arguments, drafted the manuscript
and performed computational checks. ChatGPT assisted with review, editing
and typesetting. The proposed proof awaits independent specialist verification.
Machine checks cover selected identities only.
\end{minipage}
\clearpage
\noindent\emph{Reading guide.} Theorem~\ref{main} assumes the inputs on
page~\pageref{assumptions}. Section~\ref{ambiguity} explains why residues
alone leave an ambiguity. Page~\pageref{support} lists the dependencies.
\par
\step{Channels and normalization}
We use the massless $\SU(3)$ matrix Hamiltonian with nine traceless Hermitian positions, the trace metric, unit coupling, and the Gauss constraint, with $H$ twice the physical energy as in \noteref{I}. Work at zero total transverse momentum. The incoming relative space of the $1+2$ channel has dimension nine with momentum $p$ and spin $\Sf$ of dimension 256. In the ordered outgoing $1+1+1$ channel take any orthonormal relative Jacobi momenta $(x_i,y_i)$ of \noteref{F}, with $y_i$ pointing to spectator $i$. Its spin is $\Sf\widehat\otimes\Sf$, with the common center omitted throughout. Use full Lebesgue measure and the graded permutation projection. Physical momenta are $k$ times the scaled momenta. On shell $\lambda=p^2=x_i^2+y_i^2$, and the doubled energy is $k^2\lambda$. The incoming bound state has the positive splitting phase of \noteref{K}. Write $\bS_{OI}$ for the exact outgoing-against-incoming block of \noteref{A}. Set $r=\sqrt\lambda$ and
\[
                c_d(r)=(r^{d-2}/2)^{1/2},\qquad d=9,18.
\]

\begin{thm}[Proposed breakup law]\label{main}
Assume the analytic and algebraic inputs on page~\pageref{assumptions}. For smooth incident data $f$ on $S^8$ and smooth outgoing data $g$ on $S^{17}$ with the stated symmetry, uniformly for $r$ in a compact subinterval of $(0,\infty)$ as $k\downarrow0$,
\begin{align}
 \ip{g}{\bS_{OI}(kr)f}
     &=-2\pi\ii\, k^{27/2} c_9(r)c_{18}(r)
       \int_{S^{17}\times S^8}
          \ip{g(v')}{T(rv',rv) f(v)}\,dv'\,dv
                  +O(k^{27/2+\tau}),\label{result}
\end{align}
where $\tau>0$ and $T$ is the unique rational Ward solution specified by the two residue families and tree pole structure of Theorem~\ref{F-main} of Supplement~F. The representative is the one continuous on smooth angular tests. The error is bounded by finitely many smooth seminorms uniformly on the indicated interval. The kernel is locally integrable across all outgoing pair coincidences and is not identically zero.
\end{thm}

The comparison of $T$ with the eleven-dimensional supergravity tree uses the classical action of Cremmer, Julia and Scherk \cite{CJS} and the normalization and argument of \hyperref[sub-F4]{\textup{[F, \S4]}}. In particular the graviton components are the Einstein ones. The corresponding packet law uses the same $-2\pi\ii\,k^{27/2}$, the product of the scaled momentum measures and a delta function imposing equality of doubled energies. The limit is weak in angle. Pointwise convergence of the exact kernel remains open here.

\medskip\step{Proof strategy}
A wall is a region where two particles are close relative to the distance to the third. On such a region $S$ measures the size of the pair and $R$ the long separation. We first impose an auxiliary lower bound of four on the incident orbital degree. No cut on the outgoing pair degrees enters the argument.

\begin{enumerate}
\item The stationary identity in \noteref[, Thm.~1]{A} reduces the transition to one current with prefactor $-2\pi\ii/k^2$. Thus the relevant order of the current is $k^{31/2}$. Section~2 separates the contributions to this current. Section~3 evaluates the projection on the short bound state.
\item Section~4 subtracts the long-distance force on each wall. At order eleven the original spectator gives a bound of order $R^{-11}$ per short dyadic shell. The matching of the two leading coefficients is used to improve this to $R^{-11}S^{-3/2}$ to permit summation. This is the endpoint in Proposition~\ref{local}.
\item Section~5 transforms the remaining terms to momentum space. Section~6 first restores incident degrees zero through three and then applies the Ward equations to each coefficient. The uniqueness theorem of \noteref{F} applies only after the remainder has the restricted form established in Sections~4 and 5.
\end{enumerate}

\step{Relation to earlier work}
Herderschee and Maldacena \cite{HM} computed a three-graviton amplitude
with an additional compact dimension. Sanjurjo and Zikopoulos \cite{SZ}
studied the two-body bound state numerically. Qi \cite{Sc} treats
completeness of the particle channels. In the breakup calculation of
\cite{Qi}, the ratios $|j|/|P|$, $j=a,b,c$ in that paper's notation,
stay away from $1/2$ and $1$. The projection also removes the contact
term and single poles. Our starting restriction is on the incident
orbital degree alone. We remove it in Section~\ref{finish}.
\par\medskip
\phantomsection\label{assumptions}\step{Inputs to Theorem~\ref{main}}
We specify the dependencies of the proposed proof. Bracketed letters
follow the key on page~\pageref{support}. The analytic inputs below
are hypotheses of this paper. Supplements~E and~F give the proposed
algebraic arguments with their binary and classical inputs explicit.

\smallskip\noindent\emph{Analytic inputs.}
We use binary profiles and threshold estimates \textup{[\noteid{M}, \noteid{G}]}, including the uniform resolvent bound below, and the binary scattering kernel \noteref{I} with the normalization of \textup{[\noteid{K}, \noteid{J}]}. These arguments use the zero-energy results of \cite{O}. The passage from the matrix Hamiltonian to one current requires the collision expansions and overlap estimates \textup{[\noteid{D}, \noteid{C}, \noteid{B}]} and the stationary comparison \noteref[, Thm.~1]{A}.

\smallskip\noindent\emph{Algebraic inputs.}
The low-mode and pole arguments use \textup{[\noteid{E}, \noteid{F}]}. The gravity interpretation further requires the classical supersymmetry and free massless multiplet of the theory in \cite{CJS}, with the tree comparison in \hyperref[sub-F4]{\textup{[F, \S4]}}. Section~\ref{probability} derives a norm consequence from the rational form of the proposed coefficient.

\smallskip\step{Hamiltonian and threshold input}
For clarity we give the conventions on which the reduction depends. In the invariant space let $X_i$ be traceless Hermitian matrices, $[X_i,X_j]=(X_iX_j-X_jX_i)/\ii$ and $\alpha$ a real unit spinor of dimension sixteen. With symmetric Euclidean gamma matrices and Clifford generators $\theta$ whose anticommutator is the real inner product, the doubled Hamiltonian is $H=Q(\alpha)^2$, where
\[
 Q(\alpha)=\sqrt{2}\left(
 \sum_{i=1}^9\theta(\gamma_i\alpha)\cdot(-\ii\partial_i)
 -\sum_{i<j}\theta(\gamma_i\gamma_j\alpha)\cdot[X_i,X_j]\right).
\]
The stationary comparison uses the bound of \noteref[, Thm.~1]{G}. For $s_0>1/2$, $w=(1+k^2|X|^2)^{-s_0/2}$ and $\Re z$ in a fixed compact positive interval, this bound reads
\[
 \sup_{0<k<k_0,\ \Im z\ne0}
 \big\| w(H/k^2-z)^{-1}w\big\| <\infty .
\]
It includes norm boundary values on the two sides separately. The fixed-energy assertion uses this uniformity in $k$.

\smallskip\step{Characterization of the coefficient}
We give the residues in the normalization of \noteref{F}. Write $C=-1/2$, $s=\sqrt{3}/2$, $w_i=(y_i-Cp)/s$, $t_i=(p-Cy_i)/s$, and put
\[
 P(v)=\sqrt{9/8}\,(vv^t-v^2 I/9),\qquad
 \mathfrak g=\frac{\sqrt{|S^8|}\, C_{11}}{9(2\pi)^{9/2}}.
\]
The binary coefficient $C_{11}$ is positive with $C_{11}^2=1890\sqrt{2}$ in mass-normalized coordinates \noteref{K}. Denote by $U_i$ the Clifford lift of the Jacobi transformation $(w,p)\mapsto(-Cw+sp,sw+Cp)$, and set $B_i=U_i(P(w_i)\otimes I)$. In terms of the full binary kernels $G_{11}$ and $G_{12}$ of \noteref{I}, including spin, the prescribed residues are
\[
\begin{aligned}
 \operatorname{Res}_{x_i^2=0}T
    &=\frac{\mathfrak g}{\sqrt3}\,P(x_i)\otimes G_{12}(y_i,p),\\
 \operatorname{Res}_{w_i^2=0}T
    &=-\frac{2\mathfrak g}{\sqrt3\,s^9}
         \big(G_{11}(x_i,t_i)\otimes I\big)B_i .
\end{aligned}
\]
The residues refer to complexified momenta. In any Jacobi frame the sixteen equations on $T$ are
\[
 \big(c_x(\gamma(x)\alpha)+c_y(\gamma(y)\alpha)
                       +c_p(\gamma(p)\alpha)\big)T=0
\]
for every spinor $\alpha$, with $c_p$ acting on the graded dual as in \noteref{E}. Write $X_i=x_i^2$. The solution has degree two. Its other possible simple poles lie on $p^2=0$ and $(p-y_i)^2=0$. The simultaneous poles are restricted to the paired legs specified in \hyperref[sub-F3]{\textup{[F, \S3]}}. The task is to derive the class of possible terms from the current before invoking uniqueness.

\hd{Reduction of the current}

Until Section~\ref{finish} take $f$ of incoming orbital degrees at least four in the fixed spin frame. No restriction of this kind is used on $g$. We keep the notation and actual waves of \noteref{A}. Thus $f_k,g_k$ are the two monochromatic position waves, $D_R,G_R$ their shell envelopes, with $v=kR$ and $U=1+v$ as in that paper. Let
\[
                 \mathcal I=
        \ip{(H-k^2\lambda)j_0 g}{j_I f}
           +\ip{j_D g}{\beta_I f}+\ip{j_d g}{\beta_I f}.
\]
All three terms are exact pairings at the same energy. The virtual wave $j_d$ and the short correction $j_D$ are confined to the walls. Our aim is to find $\mathcal I$ through order $k^{31/2}$. The residual estimate \noteref[, Thm.~1]{A} then suffices.

\step{Error convention}
After removing $D_R G_R$ our error rule is a first and second bound of
\begin{equation}\label{rule}
                   C R^{-11-\nu},\qquad C R^{3}
\end{equation}
on the same exterior shell expansion, for any fixed $\nu>0$ small enough. The two estimates are at rescaled and physical derivative size one, respectively, as in \noteref[, \S3]{A}. This gives an error $O(k^{31/2+\nu})$ after decreasing $\nu$ if necessary. Indeed at $v\le1$ the product of the envelopes is bounded by $k^{35/2}R^{13}$, and at $v\ge1$ by $k^{9/2}v^{-7/2}$. Interpolation gives large-shell exponent $-7/2+3<0$. Fixed logarithms allow decreasing the margins. The bounded physical core costs $O(k^{35/2})$. We use a common hierarchy of choices, with $\delta$ sufficiently small for all fixed gap exponents, the short losses $\epsilon$ arbitrarily small relative to $\delta$, and long truncations last. In estimates using $S/R\le C R^{-\delta}$ a saving from even one power of $S/R$ is retained. We do not spend fixed gap losses in those estimates.

Write $S\asymp\ang X$ for the short matrix scale, $Y$ for the spectator position and $Z$ for the resolved short coordinate. On a wall write
\[
 \begin{split}
          V_i&= A(Z_i)\otimes f_k(Y_i),\qquad
        A(Z)= C_{11} a(Z)/\sqrt\omega,\qquad
            a(Z)=|Z|^{-11}P(Z),\\
          V_*&=\sum_{l\ne i} V_l,\qquad
          \mathfrak B=H_A\cV-\cV (h_Z+h_Y),\qquad
          \mathfrak R=H_A\bM-\bM h_Y .
 \end{split}
\]
Here the subscript $A$ refers to outer reduction and $h_Z,h_Y$ are the free Laplacians with minus sign. These two differences are applied to inputs of the indicated free waves at the same energy. In the regular chart let $W_\Sigma$ be the sum of the three rank-two normalized forces of \noteref{C}, acting in their respective pair coordinates.

\begin{lem}\label{chambers}
Up to errors of \eqref{rule} the current has the following description. On a wall $i$ take the integrals, with the multiplier $\xi$ of \noteref{A}, of
\begin{align}
      &\ip{\mathfrak B g_k}{\bM f_k+\cV V_*},\label{reg}\\
      &\ip{Dg}{\mathfrak R f_k+\mathfrak B V_*},\label{short}\\
      &\ip{\bM_{\le4}dg}{\mathfrak R f_k+\mathfrak B V_*}.\label{virtual}
\end{align}
Sum over $i$ with factor $1/\sqrt3$. On the regular triple take, with the complementary cutoff,
\begin{equation}\label{bulk}
           \frac{1}{\sqrt3}\sum_i \ip{W_\Sigma g_k}{V_i}.
\end{equation}
All wall pairings use the actual short matrix space with the normalizations of \noteref{A}. The regular pairing uses full ordered Lebesgue measure. Smooth fixed outer core cutoffs are understood.
\end{lem}

\begin{proof}
The ordered density factor in \eqref{bulk} is $\sqrt6\sqrt2/6$. On the wall there is one independent physical short system. Its outgoing factor is $\sqrt3$, or $1/\sqrt3$ per term on summing the three equivalent labeled choices, as in \noteref[, \S2]{A}. On $V_*$ use the entire pair-symmetric sum. One can equally project each labeled summand in the short argument.

In the regular region the two columns are on smooth free data. The outgoing residual is the leading fast vacuum on $W_\Sigma g_k$, with first error $O(R^{9/2-25/2+C\delta})$ after stripping its envelope, by the joint expansion in \textup{[\noteid{A}, \noteid{C}]}. The incident wave there has size $R^{-9/2+C\delta}$ with its vacuum error smaller by $R^{-3/2+C\delta}$. This proves the regular formula. At the second endpoint the terms and remainders use at most $R^{9/2+1+C\delta}$ and $R^{-9/2+C\delta}$ respectively, even with a crude scalar cost. The vacuum density is normalized. A physical gap cutoff in this leading pairing may be
replaced by its slow counterpart. Two corrections have different sizes.
On the transition shell $S\asymp R^{1-\delta}$ the nested change of
coordinates in \noteref{C} shifts the slow coordinate by
$O(R^{-2+C\delta})$ in physical units. Separately, in the orthogonal
short decomposition write $|X|^2=|Z|^2+q$ with $q=O(S^{-1})$ in
Gaussian moments. Then
\begin{equation}\label{correct-radius}
 \ang X-|Z|=\frac{1+q}{\sqrt{1+|Z|^2+q}+|Z|}=O(S^{-1}).
\end{equation}
Even at $q=0$ the leading difference is $1/(2|Z|)$. A smooth switch
at scale $S$ has derivative $O(S^{-1})$. Its change is therefore
$O(S^{-2})=O(R^{-2+2\delta})$ from the bracket and
$O(R^{-3+C\delta})$ from the coordinate shift. The larger error still
improves a stripped $R^{-11+C\delta}$ pairing to $O(R^{-13+C'\delta})$.
Changes on the fast tails are rapid.

In a joining region first consider the pairings with $\beta_I$ in \eqref{short} and \eqref{virtual}. The first norm bounds on the localized outgoing additions there are $R^{-9/2+C\delta+\epsilon}$, and that on the incident residual is $R^{-9+\eta}$ by \noteref{A}. The second bounds of the same proof suffice. Thus one can use the unjoined incident residual throughout their support, also in the transition. For \eqref{reg} split the outgoing residual with a single partition $\xi,1-\xi$. The joining commutator on this regular outgoing wave has first bound $R^{9/2-14+C\delta}$ by the gain twelve in the regular comparison of \noteref{C}. The first residual bound on either unjoined side of this seam is $R^{9/2-11+C\delta}$. Replacing the incident field there by the corresponding unjoined field has first cost $R^{-15/2+C\delta+\epsilon}$ from the incident matching. These estimates meet \eqref{rule} also after multiplication by the appropriate field. At the second endpoint one may use the crude scalar and joining bounds on the regular side and the incident wave bound $R^{-7/2+C\delta+\epsilon}$ on the joining shell. Thus a partition is retained on the leading current, without differentiating any uncorrected boundary approximation.

Finally, in the wall integrals the long fast operator can be intertwined and its column canceled by formal isometry, to the indicated negligible long error. This uses \noteref[, \S3]{A} before the angular integral. In an internal or spectator integration by parts a derivative hitting the multiplier $\xi$ is confined to the seam. For the isometry a nonzero commutator uses a nonmultiplicative insertion term, gaining at least $R^{-3/2+C\delta}$ in the first bound by the refined word estimates and the cost of a rescaled cutoff derivative there. More explicitly move $\xi$ to one of the inputs in $\ip{\cJ u}{\xi\cJ v}$. The commutator on $v$ has that saving since the displaced vacuum is multiplication and a differentiated cutoff costs at most $S^{-1}$ in a short word or a fixed rescaled power $R^{C\delta}$ on the seam. For the second endpoint the same insertion terms are bounded by the refined physical derivative counts. Use the full isometry on the resulting two inputs, including the derivative of the cutoff among their word bounds. This proves \eqref{reg}--\eqref{virtual} with a single wall multiplier. No derivative of an interior dyadic partition is dropped in this argument. The isometry is used on the whole wall with a fixed lower switch and, if needed, an upper radial cutoff first. The bounded lower errors obey the core bound. At fixed $k$ the upper errors vanish by the second bounds and the envelopes. The dyadic subdivisions are used only to estimate the resulting integrals.
\end{proof}

\hd{The virtual contribution}\label{vc}

We evaluate \eqref{virtual} first. Write $\bW_{12}$ and $\bE_{12}$ for the unscaled binary momentum kernels of \noteref{F}, including the specified off-shell orientation. We use $b$ for the short unit zero state.

\begin{prop}\label{virt}
Up to an error $O(k^{31/2+\nu})$ the virtual contribution is $k^{31/2}c_9 c_{18}$ times the angular matrix element of
\begin{equation}\label{virtualanswer}
        \frac{\mathfrak g}{\sqrt3}\sum_i
          \frac{P(x_i)}{x_i^2}\otimes
                   \left(\bW_{12}(y_i,p)+\bE_{12}(y_i,p)\right),
       \qquad \mathfrak g=\frac{\sqrt{\omega} C_{11}}{9(2\pi)^{9/2}} .
\end{equation}
\end{prop}

\begin{proof}
First replace $\bM_{\le4}$ by $b$. Every positive term has first norm $O(R^{-3})$ after summing short shells, while the opposite residual starts at nine on this wall, with the bounds \noteref[, \S4]{A}. Their product satisfies \eqref{rule}. Physical derivative size one is harmless by those same estimates. In the original-spectator term $b^\dagger\mathfrak R f_k$, a fixed long coefficient $j\ge9$ has first bound $C R^{-j}S^{j-14+\epsilon}$ after multiplying the two short norms. Orders $j\ge12$ therefore give errors. For $j\le11$ the short integral can be taken to infinity, with cutoff error $O(R^{-14+C\delta+\epsilon})$ in this estimate, and converges absolutely. Its value is
\[
          b^\dagger\mathfrak R=W_{12}\quad\hbox{through long order eleven}.
\]
Here $W_{12}$ denotes the physical differential operator of long order eleven. Indeed $\bL^\dagger\mathfrak R$ has this value by \noteref[, \S2]{B}, and the left test corrections begin at three, against $\mathfrak R$ starting at nine. This identity is differential in the spectator, hence holds also against the off-shell spectator in $dg$. The two low orders vanish. Through eleven use just $d_0$ since each higher $d_m$ adds $k^m$.

For $b^\dagger\mathfrak B V_*$ use that at this wall $V_l$ for $l\ne i$ is smooth in $Z$ up to zero. Take its Taylor polynomial through degree two in $Z$, writing the terms as $\phi_m(Z,Y)$. In the first bound their sizes after the factor $R^{-9}$ of the tail for the other spectator have the extra $(S/R)^m$. At a fixed long order $j$ of $\mathfrak B$ this gives, with $b$ and the short volume included,
\begin{equation}\label{alien}
            C R^{-9-j-m} S^{j+m-11}.
\end{equation}
This is the regular residual bound of \noteref[, \S3]{A}, including the difference from the free operator on the polynomial itself. Terms $j+m\ge3$ give errors, including the Taylor remainder using the estimate with $m=3$. Thus $j=0$ since positive long orders start at three. The remaining integral extends to all short radii by \eqref{alien}. At this order $\mathfrak B=H_2 J_2-J_2 h_Z$. The tested result is zero for $m=0,1$ and for $m=2$ is
\begin{equation}\label{flux}
     \ip b{(H_2 J_2-J_2 h_Z)\phi_2}
                    =-\ip{(-\Delta A)(Z)}{\phi_2}.
\end{equation}
Indeed \noteref{D} gives the first two vanishing projections and the degree-two flux
\[
        -11(C_{11}/\sqrt\omega)\int_{S^8}\ip{P(n)}{\phi_2(n,Y)}\,dn.
\]
The fourth moment on the sphere identifies this as \eqref{flux}, since
\[
    a=\frac1{63}P(\partial)|Z|^{-7},\qquad
          -\Delta a=\frac{\omega}{9}P(\partial)\delta .
\]
Projected plane polynomials span by polarization. The expression on the right of \eqref{flux} can use the full $V_*$ instead of its quadratic Taylor term. It has long order eleven, so again only $d_0$ remains.

We record second bounds for these operations. The second bounds of the original residuals pair with a bounded short kernel and the virtual moments of \noteref[, Lemma~2]{A}. Each $j\le11$ of $\mathfrak R$ has at most four spectator derivatives by \noteref[, \S4]{B} applied to the scalar difference on $\bM$. Thus the extended tails above obey \eqref{rule} as well. For the Taylor remainder for the other spectator the regular short operator terms have joint degree $d\ge11$, at most $1+(d+1)/3$ slow derivatives, with a short Taylor threshold at most three. At positive orders $j\ge3$ no Taylor subtraction is needed. The second bounds are therefore no larger than the estimates for the regular residual in \noteref{A}, or one may bound the actual input and the few subtracted terms separately for $kS>1$. Each such monomial has at least six powers of short decay relative to the regular volume at physical derivative size one. This proves the error rule. A factor $k^m$ from $d_m$ costs nothing in the second bound.

We have reduced the two terms to the long integral of $W_{12}$, and to the negative pairing of $(-\Delta A)(Z_i)\otimes f'_k(Y_i)$ with each $A(Z_l)\otimes f_k(Y_l)$, $l\ne i$, with $f'_k$ the virtual $d_0g$ wave. Extend them across the lower switch by the respective finite part and tensor product. At their common origin the incident wave vanishes to fourth order before differentiation. The direct exterior kernel is of dilation order eleven in nine variables including derivatives, and the other product has order twenty in eighteen variables. Thus rescaling on a bounded ball gives $O(k^{35/2})$, with the positive excess of two powers at the origin also seen by a dyadic sum. In the second case $Z_i,Z_l$ are independent linear coordinates, so there is no unspecified product of singular distributions. At fixed $k$ large-radius convergence follows from the two spectator estimates, or directly on the support $Z_i=0$, where both spectator arguments have size comparable to $R$.

Taking Fourier transforms gives the binary momentum kernels. In the second term the two other spectator assignments give the factor two in Supplement~F, equation~\eqref{F-cross}. In fact, their short inner arguments have opposite orientation, which acts trivially on the even $P$. The linear change from incident split momentum to outgoing spectator gives $s^{-9}$ and the undifferentiated incident tail supplies $P(w_i)/w_i^2$ with $w_i=(y_i-Cp)/s$. For clarity the two nonunitary transforms of $A,-\Delta A$ have common coefficient $-C_{11}\sqrt\omega/9$, with just the former divided by the square. Their product, the negative sign in \eqref{flux}, and the binary Fourier factor $(2\pi)^{-9}$ give precisely $\bE_{12}$ including its sign. In the direct term scaling a finite part can add only polynomial contact terms of total degree at most two in $p,y_i$, invisible on $f$. The ratio between the outgoing normalization $(2\pi)^{-9}$ and a binary spectator normalization $(2\pi)^{-9/2}$, times \eqref{dcoef}, gives $\mathfrak g$, where we write
\begin{equation}\label{dcoef}
                  d_0(x)=\frac{C_{11}\sqrt\omega}{9}
                                      \frac{P(x)^t}{x^2}.
\end{equation}
The incoming and outgoing dilations give $k^{9/2+9}$ and the homogeneous binary momentum kernels supply $k^2$. This proves \eqref{virtualanswer}. The integrable restrictions of these transforms to the fixed energy surfaces are justified also in Section~\ref{fourier} below.
\end{proof}

\hd{Subtraction at the collision walls}\label{pieces}

We next extract the regular force term \eqref{bulk} on the whole slow space. Its distributional extension is specified as follows. For $W_l$ against $A(Z_i)$ with $l\ne i$, use independent coordinates $Z_l,Z_i$ and the tensor product of the force-coefficient distributions and $A$, with the indicated derivatives acting on the outgoing test before multiplication. Use ordinary finite parts as in \noteref{F}. For $l=i$ take for every momentum order $m$ the finite part of the product of the two coefficient functions off $Z_i=0$, homogeneous there of degree $m-20$. This extends the coefficient multiplying the indicated $m$ derivatives of the test. It is not obtained by multiplying two distributions supported at the same singularity. All choices are rotation covariant and use fixed physical cutoffs for the finite parts. Write $\mathcal I_{\rm free}$ for \eqref{bulk} so extended. The extension on a common bounded ball is harmless as in the preceding proof. For $l=i$ at $Z_i=0$ use the finite order of the short distribution on bounded sets and the fourth-order zero of $f_k(Y_i)$.

A long operator of order $j$ is counted with its $Y$ derivatives, so that the coefficient of $a$ physical spectator derivatives has degree $a-j$ in $Y$. The letter $m$ in a short Taylor polynomial below counts powers of the short momentum. A coefficient at $(j,m)$ of $\mathfrak B g_k$ is bounded, after stripping $G_R$ and $k^m R^{-j}$, by
\begin{equation}\label{BG}
                              C S^{j+m-13/2}.
\end{equation}
This follows from the regular intertwining \textup{[\noteid{C}, \noteid{B}]}. Terms with $h_Z$ on the polynomial are included in this difference. On a different-wall input the Taylor degree $m$ includes derivatives of its smooth tail and of the incident phase, and the corresponding relative gain is $(S/R)^m$ in the first bound.

\begin{prop}\label{local}
Up to $O(k^{31/2+\nu})$, the sum of \eqref{reg}, \eqref{short} and \eqref{bulk}, with the indicated cutoffs and label factors, equals $\mathcal I_{\rm free}$ plus a finite sum of the following integrals on $Y_i$:
\begin{enumerate}
\item At the original wall, coefficients of total order $n=J+m\le11$ against the spectator phases with difference $p-y_i$. The combined long order is $J$, the short momentum polynomial has degree $m$ in $x_i$, and there are at most four spectator momenta. Four require $J\ge10$.
\item At a different wall, the relative order beyond the leading nine is at most two, with phase difference $Cp-y_i$. Only two powers in all of the incident and final momenta are possible.
\end{enumerate}
Before Fourier transformation each coefficient is smooth homogeneous in $Y_i\ne0$ with finite angular content. With a total of $a$ momentum factors, including the short polynomials, its degree is $a-n$. In the second case $n$ includes the initial nine. In the first case a term with $J=0$ is independent of $Y_i$. The integrals can be extended across zero by finite parts.
\end{prop}

\begin{proof}
Keep one wall frame throughout a calculation. We display the short powers before integrating the short variables. These are shell estimates for the integrated pairing, with the two envelopes removed in the first bound.

\step{Short corrections against the incident residual}
In \eqref{short} the term with $\mathfrak R_j$ first occurs at $j=9$. For a correction of index $n'=j'+m$ formula \noteref[, \S4]{A} gives the bound
\[
        C R^{-n} S^{n-14+2\epsilon},\qquad n=n'+j.
\]
Thus $n\ge12$ contributes an error. At $n\le11$ necessarily $j'=0$ and $m\le2$. Extend the coefficient integral to the whole short space, with error at most $C R^{-14+C\delta+2\epsilon}$. The remaining short part is polynomial in $x_i$, and the long momentum count is the one on $\mathfrak R_j$. Namely $3,4,4$ for $j=9,10,11$, by the order table of \noteref{B}, the same count for the scalar defect acting on $\bM$ as for the outgoing regular column. The scalar kinetic contribution is a commutator, raising the count by at most one for an increase of two in order.

For the incident term with a different spectator in \eqref{short} a long order $j$ of $\mathfrak B$ and short degree $m'$ on the smooth $V_*$ give
\[
       C R^{-9-t}S^{t-11+\epsilon},\qquad t=n'+j+m'.
\]
Keep $t\le2$ only, with the integral again extended to all short radii. Both long indices $j,j'$ are zero. This gives precisely the second possibility of the proposition.

\step{The original spectator in the regular comparison}
Subtract the wall portion of $\mathcal I_{\rm free}$ inside \eqref{reg}, with the slow cutoff in place of the physical one. There is no subtraction left on the regular triple region by Lemma~\ref{chambers}. For the product of \eqref{BG} with $\bM_i$ we temporarily denote the long column index by $i'$ to avoid confusion with the spectator. Put $n=j+m+i'$. For $i'\ge3$ the bound is $C R^{-n} S^{n-14+\epsilon}$. Terms through eleven are integrated to infinity as above. For $i'=0$ the short state is $b$. The estimate before the subtraction is now only
\begin{equation}\label{critical}
                          C R^{-n} S^{n-11}.
\end{equation}
At $n=11$ this does not allow the extension. We need the leading coefficient of the two expressions to agree, including any derivatives on the spectator.

Here are details of that agreement. In each large short shell use smooth radial subdivisions, with derivatives scaled to the radius. The leading short expansion of $\mathfrak B$ at fixed long order $j$ is exactly the order-$j$ expansion in the wall frame of the leading vacuum on $W_\Sigma$. This follows from \noteref[, Thm.~1]{C}: the successive column intertwines through joint order eleven. At that order the column multiplying the force is just the isolated pair vacuum. All other terms give the improvement $S^{-3/2}$ over \eqref{BG}, as accounted for in \noteref[, \S3]{A}. In $b$ replace first by $J_2 A$, with norm error $O(S^{-27/2})$ by \noteref{B}, then by the leading vacuum on $A$, saving at least $S^{-3/2}$ relatively. In this calculation both vacua carry the same $\sqrt2$, and their product cancels the short quotient factor. The remaining pointwise integral is the classical one on these large short annuli. The radial subdivision in $\ang X$ may be made in $|Z|$ at a relative cost $O(S^{-2})$, since the squared normal coordinate is of order $S^{-1}$ in Gaussian moments and the bracket also adds a constant. This applies also to the smooth wall multiplier on its transition. We obtain the bound on the difference
\begin{equation}\label{saving}
                       C R^{-n} S^{n-11-3/2}
\end{equation}
on each large short shell at $n\le11$. The free coefficient expansion here is simply the short force itself at long order zero, and the Taylor terms of the two smooth long forces in $Z/Y$ with their actual derivative factors. Those Taylor terms are counted at their long order, including the spectator derivatives. On bounded short sets the subtracted finite parts are applied to ordinary smooth polynomials with the same long factors, giving finite constants. Thus the subtracted coefficient integrals extend through all short radii with an acceptable error, also at the endpoint $n=11$.

The degrees claimed follow from the product table in \noteref[, \S4]{B}. Here $\mathfrak B$ acts on the bare regular Taylor terms, so its bound follows by precisely the same addition of degrees in $H_2\cV$, $[h_Y,\cV]$ and $E_t\cV$ as in that proof. The subtracted long forces have at most four derivatives in all. A term with $m_Y$ spectator derivatives has long order at least $7+m_Y$, since the inverse powers in the coefficient of a momentum order at most four start at seven. For the isolated short force the spectator degree is zero.

\step{A different spectator in the regular comparison}
Now pair $\mathfrak B g_k$ against $\cV V_*$. At relative order $t$ in the two long expansions and two short Taylor degrees, the elementary bound replacing \eqref{critical} is
\begin{equation}\label{crit2}
                         C R^{-9-t} S^{t-2}.
\end{equation}
Indeed the norm on the second input costs $R^{-9}S^{9/2}$ before the Taylor and long factors. Keep only $t\le2$. No positive long orders occur there, and the only subtracted force needed is the short force. As above its leading vacuum pairing agrees exactly with the free one. The remaining difference on each large short shell improves \eqref{crit2} by $S^{-3/2}$. This justifies extension of the coefficient integrals. The incident Taylor terms are those of $A(Z_l) f_k(Y_l)$, $l\ne i$, at $Z_i=0$, where $Y_l=C Y_i$ in the chosen orientation. Derivatives in $Z_i$ on the phase bring at most their number of incident momenta. The other derivatives act on the smooth tail evaluated at a nonzero constant times $Y_i$ and increase its decay by their number. Thus the second class of terms is as claimed.

\step{Control of remainders at the two derivative sizes}
For precision, in all of these expansions take a fixed long index first and stop the short Taylor expansion at the first omitted degree. For multiple factors expand successively, keeping the first omitted total order and not multiplying two unnecessarily long remainders. At $kR\le1$, \eqref{critical} at the first omitted total degree is at most $C R^{-12} S$, and \eqref{crit2} at the first omitted relative degree is at most the same. The estimates also hold with a further bounded power of $S/R$ if a long term itself starts later. They follow from the Taylor remainder rule of \noteref{A}. Terms with extra short decay are smaller. Summing $S\lesssim R^{1-\delta}$ saves $R^{-\delta}$ over order eleven. At the free long forces use the ordinary Taylor remainder at ratio $|Z|/|Y|\ll1$, which has these same bounds. On bounded short sets the free subtractions are distributions of finite order. Taylor's formula applied with the required fixed short derivatives gives the same first estimate there. Indeed a derivative of the exponential already supplies its own momentum factor. On the compact set a derivative exceeding the Taylor threshold therefore cannot destroy the small-$k$ gain. There are only finitely many long terms, and the truncated tails of \noteref{A} are negligible. The coefficient extensions using \eqref{saving} and its counterpart for the other spectator cost $O(R^{-25/2+C\delta})$ for the critical products and at most $O(R^{-14+C\delta+2\epsilon})$ in the indicated noncritical original products.

We supply more detail for $kR\ge1$ since mere validity of a Taylor expansion at fixed $kR$ would not justify a monochromatic coefficient. In the original regular contribution with $i'=0$ and fixed $j\le11$, the Taylor threshold on the outgoing wave is $12-j$. At physical derivative size one, a term of joint degree $d\ge11$ and $a$ short and $m_Y$ long derivatives therefore costs at most
\begin{equation}\label{test}
             C (S/R)^{j-m_Y}
                      S^{-d+m_Y+\max(12-j,a)}
\end{equation}
in the stripped pairing, using Lemma 2 and Section 3 of \noteref{A}. To verify this bound, use the short Taylor remainder at $kS\le1$ or differentiate the actual expression and the short polynomial separately at $kS\ge1$. The volume $S^{9/2}$ cancels the norm of $b$. The joint term costs $S^{-d}(S/R)^j$ and a long derivative $R$ in this bound. If $a<12-j$, the exponent in \eqref{test} is at most one because $m_Y\le j$. Otherwise it is at most $-6$ by the joint derivative count. This gives the second estimate needed for the same remainder terms. Analogous statements for $kS$ near one use the integral form of Taylor's theorem. A retained polynomial through degree $11-j$ has exponent at most zero, so its tail estimate at infinity after subtraction can use the improved coefficient \eqref{saving} multiplied by the actual momentum factors. For instance its omitted integral from $R^{1-\delta}$ to infinity has second bound
\[
           C R^{-n+m+m_Y}
                         (R^{1-\delta})^{n-25/2},
                           \qquad n=j+m\le11,
\]
which meets \eqref{rule}. This bound uses the coefficient at infinity, not a short Taylor estimate on the wave there.

For a positive column index $i'$ the short Taylor threshold decreases by $i'$, while the second column has relative cost at most $C R^{-i'+m'_Y} S^{i'-3+\epsilon}$ with respect to $S^{-9/2}$. If the threshold rather than $a$ gives the maximum, the net short exponent after allowing $m'_Y$ is at most $1-3+\epsilon$ because $m'_Y\le i'$. In the other case it is at most $-6+4-3+\epsilon$. Long orders already beyond the threshold require no Taylor bound, using the latter estimate. This proves the same second bound, including for the extended tails by the product degrees. For the different-spectator Taylor products through the first omitted relative order three, one may lose three powers of $S$ from the short expansions at physical derivative size one. The factor $R^{-9}$ remains and the two short volumes give $S^9$. The loss is harmless since the regular residual still gives $S^{-6}$ before any such additional loss. More explicitly a term at long order $j$ contributes $(S/R)^{j-m_Y}$ and the short Taylor threshold is at most three. On the incident Taylor factor derivatives on the tail use $R^{-1}$ each, while derivatives on the phase have size at most one. For the ordered remainders the sum of the retained short degrees and the one Taylor threshold is at most three. This gives the same bound on each term. Extended tails in \eqref{crit2} have at least $S^{-3/2}$ summable decay after subtraction, and at most two momentum factors in all. For \eqref{short} the physical-size bounds on $Dg$ and the residuals of \noteref{A} suffice before expansion. On the finite expanded part use the same $m_Y$ count as above on $\mathfrak R$, and the relative-order-three estimate for the other spectator terms. The extra short decay in \eqref{short} keeps all extended tails within the rule. For the regular subtractions the physical-size bounds also follow termwise from a coefficient of order $11-m$ with $m\le4$ and from the bounded finite-part seminorm on compact short sets. These proofs use the positive monomial estimates on the same expansions or Taylor integrals, as in \noteref[, \S3]{A}. They give at most $R^{1+O(\epsilon)}$ up to logarithms on the critical remainders, well within the second bound of \eqref{rule}.

\step{Coefficient structure}
A short integral at a retained order is now over the whole short system. Its only remaining spatial variable is $Y_i$. All unscaled operators have homogeneous smooth long coefficients. At fixed order they are rotation covariant tensors, including the short inversions, which commute with rotations, and the absolutely convergent subtracted pairings. After the incident, outgoing and derivative indices are fixed they belong to a finite-dimensional space of spherical harmonics in the long direction by covariance. A physical momentum takes one degree away from the long inverse power, except for the short Taylor powers, which were never counted against that inverse power. Thus with $a$ momenta in total we get degree $a-n$. At $J=0$ the short operators are independent of $Y_i$ and there is no phase derivative in that variable. This proves all the asserted restrictions.

Finally extend each long coefficient across zero by finite parts. With the incident test of degree at least four the small-radius bound of the integrated term on a rescaled shell is $C k^{35/2} R^{13-n}$ for $R\le1$ and $k\le1$: an incident derivative in rescaled coordinates preserves the fourth-order estimate and other powers of $kR$ are at most one. Since $n\le11$ this is summable. The same estimate follows for an extension across a fixed ball by Taylor subtraction, using the small incident zero and its derivatives. Terms supported at zero of the allowed local extension order vanish there. This completes the proof.
\end{proof}

\hd{Fourier transformation on a whole energy sphere}\label{fourier}

We identify every possible term in the scaled current. All Fourier kernels below include the plane normalizations of \noteref{A}. A coefficient on $Y$ of degree $a-n$ with finite harmonics transforms to a finite sum of harmonics times radial powers of degree $n-a-9$, also permitting logarithms multiplying local polynomials in frequency. This follows by scaling the finite parts as in \hyperref[sub-F2]{\textup{[F, \S2]}}. Nonnegative polynomial degrees in position could instead yield derivatives of delta. In the present application for the original wall $n-a=J-m_Y$, which is strictly positive for $J>0$ and at least two, by \noteref[, \S4]{B}. At $J=0$ only a constant occurs. For the different spectator one has $n-a\ge9$, since each incident Taylor momentum requires at least one relative order. Thus the constant is the only case to check for delta.

\step{Local terms}
The constant gives $\delta^9(p-y_i)$ up to the scale factor. Its pairing is zero. Indeed the projection of the outgoing sphere onto $y_i$ has density a constant times $(r^2-|y_i|^2)^{7/2}$ on the ball, times a bounded angular average when the data and any momentum polynomials are included. It is continuous and zero where $|p|=r=|y_i|$. One can use an approximate delta, giving zero also in the integral against the incident variables. The other multipliers are locally integrable on the joint sphere. At the original transfer they are at worst $|p-y_i|^{-7}$ times logarithms, and in the second case at worst logarithmic near $y_i=Cp$. In each case use the bounded density of $y_i$ in dimension nine. These restrictions agree with the original large-radius integrals: multiplying first by a wide Gaussian in $Y$ convolves the multipliers with an approximate identity. A power $|q|^{-b}$ with $0<b<9$ is bounded after convolution on a bounded set by a constant times $(|q|+\epsilon)^{-b}$ for Gaussian width $\epsilon$, by splitting at $|q|/2$ or rescaling. Logarithms can use a small extra power. The long integrals at infinity converge by $D_R G_R$ and the second bounds for the retained polynomials. Gaussian removal thus gives the asserted pairing.

At order $n$ the momentum factors and the degree of the transformed coefficient give total degree $n-9$. The physical scale from \eqref{result}'s wave normalizations and this degree is $k^{9/2+n}$. Powers of $\log k$ may occur. At fixed $q=p-y_i$ the momentum polynomials have degree in $p$ at most four; when that degree is four the $x_i$ degree is at most one by Proposition~\ref{local}. At fixed $q=y_i-Cp$ the degree in $p$ is at most two. Directional harmonics of $q$ contribute only polynomials in $q$ times powers of $q^2$. These are precisely admissible terms of \hyperref[sub-E4]{\textup{[E, \S4]}}.

\step{The extended free current}
Use the ordered variables for $\mathcal I_{\rm free}$. For coinciding pair and force labels, the product coefficient in the short variable at momentum order $m\le4$ has degree $m-20$. Its finite-part Fourier transform has degree $11-m$, with possible logarithms or contact polynomials and is locally bounded. In the spectator it has just the same delta as in the preceding argument. Thus this entire term is zero. This assertion concerns a current against smooth tests, including those which are nonzero at the diagonal. It does not require deleting the diagonal in the incident or outgoing packets.

For distinct labels take the frame of the force, with spectator $i$. The inner momentum in the incident splitting and the momentum striking the force are $w_i,t_i$ of \noteref{F}, with a choice of orientation. To see the Jacobian, expand $A$ in the incident inner momentum and use spectator conservation at the force, $y_i=s w_i+C p$. The resulting factor is $s^{-9}$. The nonunitary Fourier transform of $a$ is $-(\omega/9)P(w_i)/w_i^2$. Including the position and Fourier normalizations of the split gives $-\mathfrak g P(w_i)/w_i^2$, where $\mathfrak g$ is as in \eqref{virtualanswer}. Transport into the new Jacobi spin space and sum the two choices of the incident singleton different from $i$. They reverse the struck relative momentum with its corresponding parity action, giving twice the projected binary force. Thus the contribution at $k^{31/2} c_9c_{18}$ is
\begin{equation}\label{freeanswer}
      -\frac{2\mathfrak g}{\sqrt3\,s^9}
          \sum_i\big(\bW_{11}(x_i,t_i)\otimes I\big)
                                  \frac{B_i}{w_i^2},
       \qquad B_i=U_i(P(w_i)\otimes I).
\end{equation}
We take the indicated adjoint extension of the differential expression on the outgoing side. A difference of finite parts in that convention or a scale logarithm is a polynomial of total momentum degree at most two in the force kernel. Multiplication by $B_i/w_i^2$ then gives admissible terms at $y_i-Cp$ by the fixed-transfer count of \noteref{F}. The orientation in the virtual term of Proposition~\ref{virt} is fixed independently.

Here is a joint restriction check. In the distinct-label product the short variables of the two labels are independent linear coordinates on the whole slow space. In these coordinates use a separate wide Gaussian in each variable. Momentum restriction then gives separate convolutions in the incident tail frequency and the force transfer. The tail multiplier stays locally bounded, and the force multipliers have worst degree $-2$ with possible logarithms at their zero frequency. Their arguments are a constant times $p-y_j$ for $j\ne i$. In the crossed virtual term the differentiated tail multiplier is polynomial. In the direct virtual term the force argument is $p-y_i$. Thus bounded projections of the angular measure in nine dimensions give dominated convergence, including with the factors $P(x_i)/x_i^2$ in the virtual term. Singular factors need not be pulled back as arbitrary products of distributions on the same divisor. In position space the cutoff removal is justified directly too. On $R\gg1$ away from the walls the volume and derivative bounds in Lemma~\ref{chambers} apply. Near a single wall use the critical estimates in the proof of Proposition~\ref{local} before subtraction. At physical derivative size one the short force costs at most $S^{-7}$ for $S\ge1$ and the long forces at most $R^{-7}$, times smooth derivatives. The short and spectator volumes are as there. For example a smooth incident tail gives $R^{-9}S^9 S^{-7}$ and its own singular label gives $S^{-7}$ for a short force. The short finite parts on $|Z|\le1$ at fixed large $R$ use finitely many bounded physical derivatives, so also give bounded stripped factors. These bounds suffice with the large-shell product of the envelopes, uniformly on removal of the Gaussian. On the bounded region use convergence in smooth seminorms in the respective distributional pairings. This also justifies the tensor transform at the common origin and the preceding coincident-label computation.

\step{A finite expansion}
Combining the preceding results gives, against all the indicated tests,
\begin{equation}\label{split0}
 \begin{split}
   \frac{\mathcal I}{c_9c_{18}}={}&
       k^{31/2} \big\langle g,\mathcal M f\big\rangle_{\rm ang}
       +\sum_{n\le11,\ d\ge0}
       k^{9/2+n}(\log k)^d
                   \big\langle g,L_{nd} f\big\rangle_{\rm ang}
            +O(k^{31/2+\nu}) .
 \end{split}
\end{equation}
Here $\mathcal M$ is the sum of \eqref{virtualanswer} and \eqref{freeanswer}, exactly \eqref{F-measurement} in Supplement~F. The angular bracket denotes integration of its kernel at the scaled momenta, as in \eqref{result}. The sum has finitely many terms, each $L_{nd}$ admissible, of total degree at most two ignoring logarithms. The coefficients of local extensions can equivalently be taken by scaling from the unit physical cutoff. Any scaling polynomial multiplying a logarithm from that choice has the same degree bound. In the local terms a derivative of delta in $Y$ of order at most $n-a-9$ would give a polynomial with at most $n-9\le2$ total momenta, invisible by the original incident restriction. The arguments give the error with a finite number of smooth seminorms. In particular no unproved meromorphic continuation in the momentum scale of the exact scattering operator is being used.

\hd{Recovery of the low angular modes}\label{finish}

Work with the exact block multiplied by $-k^2/(2\pi\ii c_9 c_{18})$. By \noteref[, Thm.~1]{A} it has the expansion \eqref{split0} on the high incident space, after decreasing $\nu>0$ if needed. It is a distribution on the product of the spheres satisfying the sixteen relative Ward equations. Indeed the common $k$ cancels in the intertwining of the free charges. The estimates on tensor tests imply the same distributional error on smooth joint tests, by expanding in spherical harmonic bases and using rapid coefficient decay against the polynomial bounds on each fixed seminorm. The energy parameter ranges over a compact positive interval.

Apply Lemma~\ref{E-low} of Supplement~E to recover the low incident projection by the smooth left inverse on its Ward image. On the real angular product the matrix of this finite operation is smooth also at every $x_i=0$, since the entire output energy is positive. This gives a distributional expansion with the same powers and a possibly reduced error exponent on all tests. Each coefficient now satisfies the Ward identity, by comparison of the distinct powers and logarithms, and differs from the displayed coefficient only by incident degrees zero through three. In using the polynomial reconstruction results vary the squared radius in the open positive band as well, so the identities are on the energy quadric, not just a single-radius slice.

Every coefficient except that at $k^{31/2}$ with no scale logarithm vanishes on the generic open set by Theorem~\ref{E-complete} of Supplement~E with zero prescribed part. At that one order apply Theorem~\ref{F-main} of Supplement~F. This gives the unique rational answer of the statement on the generic open set. The exclusion used for the algebra is harmless for the distributions: each measured kernel was locally integrable everywhere by Section~\ref{fourier}, and taking finitely many incident moments, multiplying by smooth coefficients and restoring a low polynomial preserves joint integrability. Thus no extra term supported on an exceptional real set can remain. The complement of generic outgoing configurations has measure zero at each positive radius, being contained in finitely many proper algebraic conditions. The conclusion therefore holds on all smooth tests, precisely \eqref{result}.

Finally, on the complex cut $X_i=0$ choose $x_i$ null nonzero, with $p,y_i$ of common nonzero square and otherwise generic. The $X_i$ residue is a nonzero tensor by Theorem~\ref{F-main} of Supplement~F and the nonzero elastic kernel. Hence the rational answer cannot vanish identically. Real positive generic momenta are Zariski dense on the energy quadric, so the coefficient is detected by smooth real-momentum caps with suitable spin states. Permutation projection does not remove it, since the construction and recovery are permutation equivariant on the invariant channel, or equivalently by the symmetry of the tree. This completes the proof.

\step{Limitations}
This argument is for one rank and the first nonzero order of a particular change of channel. It does not control the next term, sums over longitudinal partitions with the rank growing, or the complete matrix S-matrix. A zero relative velocity in the statement concerns a smooth test supported across it, not a separate pointwise value there. The classical comparison makes no assumption about a nonperturbative construction of gravity.

\hd{What the collision estimate excludes}\label{ambiguity}
A contribution to the amplitude can have zero residue on every ordinary
factorization channel and still change a smooth angular measurement.
The issue is which other singularities can occur. Here we give a direct
test of the example in \cite[Appendix~F.5]{Qi}. It uses the form of
the measured coefficient in \eqref{split0} even before one attempts a
general Ward reconstruction.

\step{One long separation}
At large hyperradius two different pairs cannot both be short. Indeed
two distinct pair coordinates are an invertible linear change of the
two relative coordinates. If both were $O(R^{1-\delta})$, the
hyperradius would have the same bound, contrary to its size $R$.
Thus, on any one collision region, only the spectator separation can
remain long after the short integration. This observation alone gives
no degree bound. To get one, one must subtract the resolved pair force
and justify integrating the short Taylor coefficients. At the critical
order in Proposition~\ref{local}, summing $R^{-11}$ over dyadic short
shells could leave a logarithm. Matching the two descriptions gives
$R^{-11}S^{-3/2}$ instead. This summable bound is where the argument
depends on the quantitative overlap estimate.

Write $\sigma=p^2=x_i^2+y_i^2$, $X_i=x_i^2$, $Y_i=y_i^2$,
$a_i=(p-y_i)^2$ and $b_i=(y_i-Cp)^2$. Here $Y_i$ denotes a momentum
square. The resulting restriction on a difference of two candidates
with the same prescribed term $\mathcal M$ is
\begin{equation}\label{difference}
 \Delta=L_{\le3}+\sum_{i,q,\lambda,d}
              (q^2)^\lambda(\log q^2)^d F_{i,q,\lambda,d}(q,x_i,p),
 \quad q\in\{p-y_i,y_i-Cp\}.
\end{equation}
The finite sum has the polynomial and degree restrictions of
\hyperref[sub-E4]{\textup{[E, \S4]}}. The low term $L_{\le3}$ is a polynomial of
degree at most three on the incident sphere. Its outgoing coefficients
need not be analytic. Equation~\eqref{difference} is a consequence
claimed for the leading coefficient under the hypotheses of
Theorem~\ref{main}. Imposing matching factorization residues in isolation
would give no reason for this restriction.

\begin{lem}[A test for an additional pole]\label{pole-test}
Suppose a rational $\Delta$ has the form \eqref{difference} on a generic
real open set at $\sigma=1$, for the whole incident sphere. On the
complex quadric consider a nonconstant line $p(t)=p_0+tv$ with
$p_0^2=1$, $p_0\cdot v=v^2=0$. Wherever all six transfers have nonzero
square, the fourth derivative in $t$ of $\Delta$ has no pole in the
outgoing variables.
\end{lem}
\begin{proof}
For fixed generic real outgoing data the difference between the
rational expression and the finite sum is low. If the equality is
distributional, project this difference onto the low incident modes
to obtain its coefficients on any open set where the expressions are
smooth. Continue in the incident sphere first. A polynomial of degree at
most three restricts to a cubic or less on every such line. Four
derivatives therefore give an identity involving only the rational
expression and the differentiated finite sum.

For precision, the identity continues on the space of $(p_0,v)$ above,
times the outgoing quadric. The incident sphere is irreducible and the
nonzero null vectors in its tangent spaces form a locally trivial family
of punctured irreducible quadrics in complex orthogonal frames. The real
outgoing sphere is a set of uniqueness for holomorphic germs on its
complexification. Continue along paths avoiding the transfer divisors
and possible poles, choosing branches along each path. Near any point
off the transfer divisors every term on the right has a holomorphic
branch. A pole of the rational left side there is impossible.
\end{proof}

\step{A polarization for the deformation in (F.3)}
Use the five-graviton tree $M$ in fixed transverse spin frames. For
the ten two-leg invariants $s_{ab}$ define
\[
 \Pi=\prod_{a<b}s_{ab},\qquad N=\Pi M,\qquad
 D_i=\sigma^2+X_i^2+Y_i^2 .
\]
At the fixed longitudinal momenta, $\Pi$ is a nonzero constant times
$\sigma\prod_i X_i a_i b_i$. Tree propagators cancel in $N$.
Up to an overall nonzero factor the addition in
\cite[Eq.~(F.3)]{Qi} is $N\sum_i D_i^{-5}$. Its ordinary residues
vanish. To use Lemma~\ref{pole-test} one must exhibit a polarization
for which a new pole survives differentiation \emph{away} from all
ordinary cuts.

All contractions below are complex bilinear. Set $\sigma=1$, let
$u^2-u+1=0$, put $h=1-u$, and use orthonormal vectors $e_j$ to set
\[
 x_i=\sqrt u\,e_1,\quad y_i=\sqrt h\,e_2,\quad
 p(t)=-\frac{h+1/4}{\sqrt h}e_2+
 \sqrt{1-\frac{(h+1/4)^2}{h}}\,e_5+t(e_1+\ii e_3).
\]
Then $D_i=2(u^2-u+1)$ has a simple zero as $u$ varies. For the two
remaining indices $j,l$, the Jacobi rotations give
\[
 X_j=X_l=\tfrac34-\tfrac u2,\qquad
 D_j=D_l=\tfrac98,\qquad
 b_i=0,\quad a_i=\tfrac32+3h,\quad
 b_j,b_l=\tfrac98\pm s\sqrt u\,t.
\]
Here the pair $b_j,b_l$ takes the two signs in either order.

On the two incident legs use the same shape polarization $zz^t$,
$z=(e_6-\ii e_7)/\sqrt2$, and on outgoing legs $j,l$ its dual.
On leg $i$ use $ee^t$ with $e=e_3+\ii e_4$. At the cut $b_i=0$
the weight in the unused $6,7$ plane selects the charged shape
polarization on the internal line. The two-derivative stress vertex
contracted with $ee^t$ is proportional to
$(e\cdot p)^2=-t^2$ with a nonzero factor, since $e\cdot y_i=0$.
In the unused plane the two traceless metric components are a
complex scalar $\phi$. With the shape coordinate $w=\sqrt{8\pi G}\,\phi$
the reduced kinetic term is
$-\partial\phi\cdot\partial\bar\phi/(1-8\pi G|\phi|^2)^2$ in the
Einstein frame of \noteref[, \S6]{I}. Its quartic term gives
$16\pi Gs_{\rm M}$ for this assignment of charges.
For the remaining four shape states the two stress exchanges and
the scalar contact give, in Mandelstam variables,
\[
 8\pi G\left(\frac{s_{\rm M}u_{\rm M}}{t_{\rm M}}
        +\frac{s_{\rm M}t_{\rm M}}{u_{\rm M}}+2s_{\rm M}\right)
       =8\pi G\,\frac{s_{\rm M}^3}{t_{\rm M}u_{\rm M}} .
\]
This uses $s_{\rm M}+t_{\rm M}+u_{\rm M}=0$ and the binary
normalization of \noteref[, \S6]{I}. Here $s_{\rm M}=2X_i$ and
$t_{\rm M},u_{\rm M}$ are nonzero constant multiples of $a_j,a_l$,
respectively. Taking the residue to evaluate the \emph{polynomial}
$N$ gives, up to a fixed nonzero factor,
\begin{equation}\label{cut-polynomial}
 N\big|_{b_i=0}
 =u^4\left(\tfrac34-\tfrac u2\right)^2
  \left(\tfrac32+3h\right)(-t^2)
           \left(\tfrac{81}{64}-\tfrac{3u}{4}t^2\right).
\end{equation}
For example, reduce the coefficient of $t^4$ on the right modulo
$u^2-u+1$. In the displayed normalization it is
\[
 \frac{3u^5}{4}\left(\tfrac34-\tfrac u2\right)^2
           \left(\tfrac32+3h\right)=\frac{9u-171}{128}.
\]
In particular the fourth derivative is nonzero at either root.

\step{Leaving the cut}
Perturb the $e_2$ coefficient of $p(t)$ and adjust its $e_5$
coefficient to preserve $p(t)^2=1$. This is possible locally because
the original $e_5$ coefficient is nonzero. The fourth derivative
of $N$ stays nonzero by continuity. A generic small perturbation and
a generic nearby $t$ avoid every ordinary divisor. Keep this perturbation
while varying $u$ through the root. Only $D_i$ vanishes, and each
$D_j$ is independent of $t$. Thus the fourth derivative of the
addition has a pole of order five, contrary to Lemma~\ref{pole-test}.
The cut evaluation alone would not have established this conclusion.

For the soft variants of \cite[Appendix~F.5]{Qi}, the $i$th summand
has the extra factor $[1-(1-v_i)^n]^m$ with
$v_i=(Y_i-1)^2(Y_i-1/4)^2/D_i^2$ at unit energy. The numerator of $v_i$ is nonzero at either root, so the pole order becomes $5+2mn$ for positive
integers $m,n$. This tests the explicit deformations. The general
uniqueness argument uses the Ward equations in Supplements~E and~F.
Neither argument gives a general locality theorem for BFSS or assumes
complex analyticity of its exact finite-energy scattering operator.

\hd{A lower bound for the breakup probability}\label{probability}

Let $A_r$ denote the integral operator multiplying $k^{27/2}$ in \eqref{result}, including $-2\pi\ii c_9(r)c_{18}(r)$. For a unit incident state $f$, the inclusive probability at this energy is the squared norm of the outgoing breakup component. Summing over a fixed finite set of angular modes commutes with the limit in Theorem~\ref{main}. Summing over all modes requires control of the discarded part of the angular expansion. We first show that the proposed limiting coefficient has finite squared norm.

\begin{cor}\label{normcor}
Assume Theorem~\ref{main}, including the rational representation of \hyperref[sub-F3]{\textup{[F, \S3]}}. Then $A_r$ is Hilbert--Schmidt, uniformly for $r$ in a compact subinterval of $(0,\infty)$. For every smooth incident state $f$ at such a fixed $r$,
\[
 \liminf_{k\downarrow0} k^{-27}\|\bS_{OI}(kr)f\|^2
                      \ \ge\ \|A_r f\|^2 .
\]
\end{cor}
\begin{proof}
For fixed $p$ with $|p|=r$, the simple denominators in the representation are
\[
 r^2,\qquad |x_i|^2,\qquad
 \tfrac43|y_i+p/2|^2,\qquad |p-y_i|^2.
\]
Each summand contains at most two of them. In any Jacobi frame the pushforward of the outgoing angular measure under either nine-dimensional projection has a density proportional to $(r^2-|z|^2)_+^{7/2}$, by integration in the other nine coordinates. The proportionality factor is bounded on the indicated band. Thus $|z-b|^{-2}$ has uniformly bounded fourth power integral for any $b\in\R^9$. On the unit ball about $b$ this follows from
$\int_0^1 h^{8}h^{-8}\,dh=1$, and outside it the integrand is bounded by one. By H\"older's inequality the product of any two inverse denominators is in $L^2$, without any independence condition on the projections. The numerators are bounded on the band and the spin spaces are finite dimensional. Integration over incident angles proves the first claim.

Let $P_L$ project onto outgoing spherical harmonics of degrees at most $L$, with all spins and the required permutation symmetry. Write $B_k=k^{-27/2}\bS_{OI}(kr)$. For each fixed $L$, Theorem~\ref{main} gives $P_LB_k f\to P_L A_r f$ in norm, by testing against a finite orthonormal basis. Now use $\|B_k f\|\ge\|P_L B_k f\|$ and let $L$ tend to infinity.
\end{proof}

\step{What would imply equality}
For fixed $f$ the orthogonal decomposition
\[
 \|B_k f\|^2=\|P_L B_k f\|^2+\|(1-P_L) B_k f\|^2
\]
shows exactly what remains to be estimated. The first term converges to $\|P_LA_r f\|^2$ for each $L$, and these limits increase to $\|A_r f\|^2$. Consequently $\|B_k f\|^2\to\|A_r f\|^2$ holds if and only if
\[
 \lim_{L\to\infty}\limsup_{k\downarrow0}
         \|(1-P_L) B_k f\|^2=0.
\]
A sequence of normalized harmonics of increasing degree can tend to zero on every fixed smooth test. For instance, take degree tending to infinity at a rate comparable to $1/k$. Repeated use of the spherical Laplacian on the test function makes the pairing smaller than any fixed power of $k$, with a corresponding seminorm bound. This example explains why the smooth-test error in Theorem~\ref{main} alone cannot give the matching upper bound. It makes no assertion that the physical scattering operator has such a component.

\clearpage
\phantomsection\label{support}
\addcontentsline{toc}{section}{Supporting results and changes in this revision}
\section*{Supporting results and changes in this revision}
\noindent\emph{Changes from \href{https://hexagonmath.org/2612.02982v1}{hexagon:2612.02982v1}.}
Equation~\eqref{correct-radius} corrects the estimate for the bracketed
short radius in the regular region. Section~\ref{ambiguity} tests the
deformations of \cite[Appendix~F.5]{Qi} on and off a factorization cut.
Supplements~E and~F now give the Ward and residue arguments used in
Section~\ref{finish}. The scope of the proposed smooth-test limit and
the one-sided probability bound is unchanged.

\step{How to read the references}
Numbers in brackets refer to the bibliography. Letters retain the
notation of the original supporting volume. In each supplement,
sections, statements and equations are numbered locally. The other
page ranges below refer to the restricted 169-page volume deposited at
\href{https://doi.org/10.5281/zenodo.25294791}{doi:10.5281/zenodo.25294791}.
We assume results invoked from those notes. A separate preprint on the threshold estimate is linked under G.

\medskip
\begingroup\small
\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.27}
\noindent\begin{tabular}{@{}p{.055\linewidth}p{.758\linewidth}r@{}}
\hline
\strut\textit{Key}&\textit{Supporting result}&\textit{Location}\\
\hline
\leavevmode\hypertarget{support-A}{A} & \raggedright Stationary comparison waves for breakup of a matrix bound pair & 17--26 \\
\leavevmode\hypertarget{support-B}{B} & \raggedright A bound pair and two escaping particles in a three-body matrix channel & 27--33 \\
\leavevmode\hypertarget{support-C}{C} & \raggedright Successive reduction in a three-particle channel & 34--42 \\
\leavevmode\hypertarget{support-D}{D} & \raggedright Low momentum jets at a matrix pair collision & 43--46 \\
\noteid{E} & \raggedright \hyperlink{support-E}{What the supercharges determine at five points} & Here, p.~\pageref{supp-E} \\
\noteid{F} & \raggedright \hyperlink{support-F}{Two binary interactions and the five-graviton residues} & Here, p.~\pageref{supp-F} \\
\leavevmode\hypertarget{support-G}{G} & \raggedright The bottom of the continuous spectrum of supersymmetric matrix mechanics (\href{https://hexagonmath.org/2612.03032v1}{hexagon:2612.03032v1}) & 63--72 \\
\leavevmode\hypertarget{support-I}{I} & \raggedright Four-graviton exchange at fixed matrix size & 82--100 \\
\leavevmode\hypertarget{support-J}{J} & \raggedright Absolute matrix tails from the fourth velocity coefficient & 101--108 \\
\leavevmode\hypertarget{support-K}{K} & \raggedright The diagonal boundary contribution and the absolute BFSS splitting law & 109--122 \\
\leavevmode\hypertarget{support-M}{M} & \raggedright Binary profiles at the BFSS threshold & 135--153 \\
\hline
\end{tabular}
\endgroup

\step{Where the restrictions enter}
Theorem~1 of \noteref{A} reduces the transition to a stationary
current for incident orbital degrees at least four. Outgoing pair
momenta may vanish. The matching in Sections~4 and~5 restricts the
remainder to the class used by Supplement~E. Theorem~\ref{F-main} of Supplement~F
identifies the coefficient only in this class. An error in the threshold
estimate or in the overlap at joint order eleven could therefore affect
the physical conclusion even if the algebraic arguments hold.

\clearpage
\setcounter{subsection}{0}\setcounter{theorem}{0}\setcounter{equation}{0}
\renewcommand{\thesubsection}{\arabic{subsection}}
\renewcommand{\theHsubsection}{E.\arabic{subsection}}
\renewcommand{\theHtheorem}{E.\arabic{theorem}}
\renewcommand{\theHequation}{E.\arabic{equation}}
\fancyhead[CO]{\small\itshape Ward identities at five points}
\phantomsection\label{supp-E}\hypertarget{support-E}{}
\addcontentsline{toc}{section}{E. What the supercharges determine at five points}
\section*{Supplement E\\[3pt]What the supercharges determine at five points}
\begin{abstract}
We study the sixteen relative supersymmetry equations in nine transverse dimensions on a two-to-three energy surface. A polynomial of degree at most three in the incoming direction cannot carry a solution. We prove a stronger division statement when the right hand side is polynomial, even across the complex zero-energy divisor. A separate calculation at a fixed momentum transfer rules out individual wall terms, including their null residues, in a specified range of derivative orders. Together these give a criterion extending partially measured kernels to rational amplitudes. The restrictions on a measurement are hypotheses, in particular the absence of arbitrary denominators in the outgoing momenta. No analyticity of a quantum scattering operator is presupposed.
\end{abstract}

\subsection{Clifford conventions}\label{sub-E1}

Work over $\C$. Write $V=\C^9$ with its complex bilinear metric and $D=\C^{16}$ with the symmetric gamma matrices $\gamma(v)$ for $v\in V$. Use the irreducible Clifford module $\Sf$ for $D$ with generators $\cl(a)$ of square $a^2$ for $a\in D$. Thus $\cl=\sqrt2\,\theta$ in \noteref{I}, \noteref{D}. Use $\Sf=44\oplus84\oplus128$ as a $\Spin(9)$-module, with the traceless symmetric square, third alternating power and gamma-traceless vector spinor, respectively. We use the standard action $\rho$ on these spaces. Its restriction to $\Spin(9)$ implements conjugation of Clifford generators by the spin action on $D$. Put
\[
      P(z)=\sqrt{9/8}\,(zz^t-z^2 I/9).
\]
For a nonzero null vector $z$, $\ker\gamma(z)=\im\gamma(z)$ is a maximal isotropic subspace in $D$. Its Clifford generators have common kernel $\C P(z)$, also on identifying the dual by the invariant pairing \noteref[, Lemma 1]{D}. Indeed the common kernel is one-dimensional in the exterior model. For $z=e_1+\ii e_2$ the annihilators have one common half-weight under the plane rotation, and the kernel has extremal weight two of the corresponding sign. This is the line of $zz^t$. Conjugacy proves the general case.

Let the variables $p,x,y\in V$ satisfy
\[
                p^2=x^2+y^2=\sg .
\]
The amplitudes have values in $\mathcal H=\operatorname{Hom}(\Sf,\Sf\widehat\otimes\Sf)$. Use three mutually anticommuting Clifford actions $c_x,c_y,c_p$ with squares $+,+,-$, respectively. The last one is on the graded dual. For instance on a homogeneous map $T$ it acts by $-(-1)^{|T|}T\cl(a)$. On even maps the equations below express ordinary intertwining. The Ward operator is the family
\begin{equation}\label{E-ward}
   \Wa_\alpha=c_x(\gamma(x)\alpha)+c_y(\gamma(y)\alpha)
                          +c_p(\gamma(p)\alpha),\quad \alpha\in D .
\end{equation}
It is Clifford multiplication by a totally isotropic system of vectors. We use the notation $\Wa F=0$ for all sixteen equations. Real momenta on a positive energy shell admit complex-valued amplitudes. There is no reality constraint in the algebra.

\step{Turn a unit momentum}
For $v^2=1$, passing from a fixed $e$, $e^2=1$, to $v$ changes the relevant generators by the rotation
\[
     M(v)=\rho(\gamma(v)\gamma(e)).
\]
It is polynomial of degree at most four on the sphere. On the vector representation the rotation acts by the two reflections $H_v H_e$, $H_v=I-2vv^t$. On the third alternating power the update for $H_v$ is only quadratic, by rank one. On the vector spinor the degree is at most three. On the 44 the term of degree four is the double update. In particular its degree-four harmonic part is nonzero: contract the input and output against traceless tensors and evaluate the top polynomial at a null vector $v$. One can have both contractions with $vv^t$ nonzero.

For $\sg\ne0$ a solution of \eqref{E-ward} at fixed $x,y$ has the following elementary description. The sixteen outgoing generators divided by $\sqrt{\sg}$ give a Clifford system. Its module is a direct sum of copies of $\Sf$. After identifying the input system at $e$, the even intertwiners in each copy are scalar, or zero if a parity restriction intervenes. In homogeneous notation odd anticommuting intertwiners differ from the scalar intertwiners by the fixed grading. Thus in a fixed outgoing basis each component in a full copy has the form of a scalar function times $M(v)^{-1}$, up to fixed invertible factors, $v=p/\sqrt{\sg}$.

\begin{lem}\label{E-low}
No nonzero solution at fixed $x,y$ with $\sg\ne0$ is polynomial of degree at most three in $p$ on the sphere. Moreover, knowledge of the part of a solution of degrees at least four in $p$ recovers the entire solution by a continuous linear operation on distributions, locally smoothly in the outgoing variables on the positive real shell.
\end{lem}
\begin{proof}
In the polynomial case the scalar function in each copy is polynomial on the sphere by multiplication by the inverse matrix. Use a representative of least degree. The associated graded ring is the domain $\C[v]/(v^2)$, so multiplication by an entry of genuine degree four has degree at least four on any nonzero polynomial. This gives the first assertion. For the second use the projection $L$ to degrees at most three in $p$. Solve
\[
               \Wa L T=-\Wa(1-L)T
\]
on the finite-dimensional low space. On the right one needs only the degrees through four of the result, hence only finitely many coefficients of $T$. The matrix on the left has a smooth left inverse by the first assertion, for instance its real-shell least squares inverse. This also works for joint distributions by duality.
\end{proof}

\step{Two output variables at zero total square}
At $x^2=-y^2\ne0$ the outgoing family in \eqref{E-ward} is maximal isotropic. Its common kernel is one line. We need the least polynomial degree of that line.

Choose $\Omega_0\in\Sf\widehat\otimes\Sf$ killed by $c_x(a)+\ii c_y(a)$ for all $a$. It has full Schmidt rank since a nonzero range is invariant under all generators. Its $44\otimes44$ block can be fixed as the identity tensor: the line is rotationally invariant and the three irreducibles are inequivalent. In the ring $x^2+y^2=0$ put $X=x^2$ and
\begin{equation}\label{E-omega}
 \Omega(x,y)=X^4\left(\rho\left(\gamma(x/\sqrt X)\gamma(-\ii y/\sqrt X)\right)
                      \otimes I\right)\Omega_0.
\end{equation}
This is a polynomial of degree eight, independent of the square root. The two reflections on each vector index and the spin action above show that only the 44 block survives at $X=0$, with value
\begin{equation}\label{E-edge}
           \frac{128}{9}(x\cdot y)^2 P(x)\otimes P(y).
\end{equation}
In fact the twofold reflection has leading double update $4x(x\cdot y)y^t$ up to sign after multiplication by $X^2$. Its tensor square gives the formula. The line solves the equations by conjugation, taking $a=-\ii\gamma(y)\alpha$ in the equations on $\Omega_0$.

Any polynomial section of the line on this quadric is a polynomial multiple of $\Omega$. Indeed the vector is nonzero away from $X=0$ and also generically on $X=0$ by \eqref{E-edge}. The latter divisor is irreducible, a product of null cones. A rational coefficient in a line section therefore has no divisor of poles and is regular. Here and below we use the elementary normality criterion for hypersurfaces, regularity in codimension one and the complete intersection depth condition. The quadric has just the vertex as singular locus. In particular a homogeneous nonzero section has degree at least eight.

\subsection{A division lemma for incident low modes}\label{sub-E2}\label{E-division}

The following stronger property is needed when extending residues. An inverse on real spheres by itself does not preclude powers of $1/\sg$.

\begin{prop}\label{E-div}
Let $T$ have incoming degree at most three. Suppose $\Wa T=B$ on a real open set of $x,y$ with all incident directions, where $B$ is polynomial of total degree at most three in $x,y,p$. Then $T$ is the restriction of a polynomial of total degree at most two on the energy quadric. The assertion also holds for distributional identities on that open set.
\end{prop}

\begin{proof}
Decompose $T$ into the harmonic homogeneous representatives in $p$ of degrees $0,1,2,3$, using $p^2=\sg$ to eliminate traces. Use the analogous representation through degree four for $\Wa T$. This is a matrix over $\C[x,y]$. It is injective at all $\sg\ne0$ by Lemma~\ref{E-low}. The right side therefore determines a rational solution by a maximal minor on a nonempty open set. The consistency identities hold as polynomial identities by real density. Local inverses and equality on overlaps show that the rational solution has poles only on $\sg=0$. This reasoning applies to distributions too, by multiplication with smooth left inverses. Separate total degrees under joint dilation. A piece of $B$ of degree $d$ gives a rational solution of degree $d-1$ by uniqueness. We use only that this is at most two.

Suppose $T$ has exact pole order $l>0$. Put $A=\sg^l T$ with polynomial coefficients. At a generic point of $\sg=0$, some coefficient of $A$ is nonzero. Near such a point take $\sg$ as a transverse parameter and keep $x^2\ne0$. The output Clifford vectors $u_i$ of \eqref{E-ward} at an orthonormal basis of $D$ satisfy $(u_i,u_j)=\sg\delta_{ij}$. They are independent at the divisor. Choose analytic complementary isotropic vectors $f_j$ with $(u_i,f_j)=\delta_{ij}$. Indeed choose a fixed maximal isotropic plane transverse to their span at the point, and invert the pairing matrix. The vectors $e_i=u_i-\sg f_i/2$ give the opposite isotropic plane. Use its exterior model with creation $\epsilon_i$ and contraction $\iota_i$, so the output action has the form
\[
                        \epsilon_i+\sg\iota_i .
\]
An analytic basis follows by choosing a local generator of the common contraction kernel and applying the creation operators. This change has no $p$ dependence. In a tensor product description the last Clifford operators are, up to the exterior grading, the fixed incoming Clifford matrices with negative square. We denote their input part by $b_i(p)$.

Let $a$ be the coefficient of the top exterior monomial of $A$ in this model. For any subset $I$ of $h$ distinct indices, its complementary coefficient is
\begin{equation}\label{E-ad}
          \pm\left(\prod_{i\in I} b_i(p)\right) a
                   \pmod{\sg^l}
\end{equation}
in the analytic coefficient ring with $p^2=\sg$. To see this take an equation of $\Wa A=\sg^l B$ and read the component containing index $i$. The contraction term cannot contribute to a component containing $i$. It thus relates the coefficient missing $i$ to that containing $i$. Iterate. The error is $\sg^l$ times a polynomial in $p$ with analytic coefficients. In particular the harmonic representatives of $a$ are not all zero modulo $\sg$.

\step{Upper bound on pole order}
Put $\sg=t^2$ and $p=t v$, $v^2=1$. The first nonzero power in $a(t^2,tv)$ is $t^L$ with $0\le L\le3$, by harmonic independence. Write its coefficient as $a_L(v)$. For $0\le h\le8$ the part of the error in \eqref{E-ad} of spherical degrees at least four is $O(t^{2l+4})$, since four powers of $p$ are necessary. The actual complementary coefficient has no such part. If $l\ge4$, then $L+h\le11<2l+4$. Thus every function
\[
                  \left(\prod_{i\in I} b_i(v)\right) a_L(v),
                       \qquad |I|\le8,
\]
has degree at most three. The same holds for the larger subsets since the full product of sixteen is a fixed chirality times a constant, independent of $v$ by $\det\gamma(v)=1$. The relations \eqref{E-ad} with $\sg=1$ and no error now construct a nonzero degree-at-most-three solution with output operators $\epsilon_i+\iota_i$. Precisely, take top coefficient $a_L$ and descend by the containing-index equations with the exterior signs. Anticommutation for distinct indices makes the order consistent. The missing-index equations follow by squaring each one-index action, since the two squares are opposite. This contradicts Lemma~\ref{E-low}, whose proof used only a standard outgoing Clifford system. Hence $l\le3$.

\step{Lower bound on pole order}
Restrict $A$ to the divisor, with $p^2=0$. Its component of degree zero in $p$ is zero there. For this, the degree-four part of \eqref{E-ad} on that cone for $h=4$ gives
\[
               b_{i_1}(p)\cdots b_{i_4}(p)\,a(0,0)=0
\]
for all null $p$ and distinct indices. Since $b_i(p)$ anticommute there, this is the condition for any four elements of $\im\gamma(p)$. The intersection of the kernels of all such products at all null $p$ is zero. Indeed it is $\Spin(9)$-invariant. For one null $p=e_1+\ii e_2$, the exterior realization shows that the common kernel of the products of length four consists of weights $2,3/2,1,1/2$ under that plane rotation: fewer than four excitations away from the annihilated line. No nonzero invariant subspace can have only these weights since a rotation in $\SO(9)$ reverses the plane rotation. This gives $a(0,0)=0$ and \eqref{E-ad} gives the assertion on $A$.

Take the least remaining degree $m\ge1$ of $p$ on the divisor. The equation there in degree $m$ says that the outgoing part of $\Wa$ kills each coefficient. Thus each is a polynomial section of the line \eqref{E-omega}, with the input index as multiplicity. But its degree in $x,y$ is at most $2+2l-m\le7$. This contradicts the degree-eight minimum. Consequently there is no pole. The rational coefficients are polynomial, which proves the claim.
\end{proof}

\subsection{Two tests at a momentum transfer}\label{sub-E3}

Allow a fixed orthogonal change of the two output coordinates and their Clifford copies. We still write $x,y$ in the chosen frame. Consider two kinds of transfer
\[
               q=p-y\quad(\mathrm A),\qquad
               q=y-Cp,\quad -1<C<1\quad(\mathrm B).
\]

\begin{prop}\label{E-pencil}
At fixed $q\ne0$ in the complexified variables impose the energy equation.
\begin{enumerate}
\item In case A suppose a solution of \eqref{E-ward} is polynomial of degree at most four in $p$ with $x$ fixed. For null $q$ assume also that the top coefficient, measured in the free $p$ coordinates after eliminating $p\cdot q$, is a polynomial of degree at most three in $x$. Then it vanishes.
\item In case B a solution polynomial of degree at most three in $p$ vanishes, for generic $x$, both at null and nonnull $q$.
\end{enumerate}
The assertions apply to polynomial identities for generic $x$ on each indicated shell.
\end{prop}

\begin{proof}
In case B set $s=(1-C^2)^{1/2}$. In the two copies of opposite sign make the fixed isometry taking $(y,p)$ to
\[
                   (q/s,(p-Cy)/s).
\]
The second coordinate has square $x^2+q^2/s^2$, generically nonzero. The isometry of Clifford vectors is implemented on the module, or one can simply use the new three mutually anticommuting systems. Lemma~\ref{E-low} applies, since the new incident coordinate is an invertible affine function of the old.

In case A take $e^2=1$, $e\cdot q=0$, and vary $p$ by $t e$ holding $x,q$ fixed. Write $L+t M$ for the Clifford vectors of \eqref{E-ward}. Both $L$ and $M$ have isotropic images. Their cross pairing is the skew form $-\gamma(q)\gamma(e)$ on $D$, of rank $r=16$ for $q^2\ne0$ and $r=8$ for null $q$. Choose a complement of its kernel. On the complement the two images span a nondegenerate space of dimension $2r$. The common kernel of the corresponding $r$ equations in its spinor module is a line varying polynomially with $t$, with a nonzero constant and a nonzero term of degree $r/2$. In fact use the $L$ vectors as contractions and dual creators from the $M$ vectors. The equations are contractions plus $t$ times exterior multiplications by a nonsingular skew matrix. The solution is the exterior exponential of the corresponding two-form times $t$ with the sign that cancels the contractions. Its scalar component is one and its top component is a nonzero Pfaffian times $t^{r/2}$. In the full module any polynomial solution is this vector times a polynomial in the residual spinor module, as is seen from its scalar component. This proves vanishing for $r=16$.

For $r=8$, degree at most four forces a constant residual spinor. For $\alpha\in\ker\gamma(q)$, both $L(\alpha)$ and $M(\alpha)$ lie in the orthogonal complement of the nondegenerate space. Their equations therefore kill the residual coefficient separately. The coefficient $A_4$ of $t^4$ is killed by every $M(\alpha)$, by the degree-five equation. It is also killed by $L(\alpha)$ for $\alpha\in\ker\gamma(q)$, by the preceding observation. For these $\alpha$ the last two components of $L(\alpha)$ agree and are the last two components of some $M(\beta)$ since $\gamma(e)$ is invertible. Consequently
\[
                  c_x(\gamma(x)\ker\gamma(q))A_4=0.
\]
At $x^2\ne0$, the subspace inside $c_x$ is the image of
\[
       \gamma(x)\gamma(q)\gamma(x)
                     =\gamma(z),\qquad z=2(x\cdot q)x-x^2q.
\]
The vector $z$ is null. Each component in the other spin systems must lie on $\C P(z)$ in the $x$ system. This is a primitive polynomial line of degree four in $x$. Indeed $z$ can vanish only where $x^2=x\cdot q=0$, of codimension two, since $x$ proportional to a null $q$ also satisfies those equations. Thus the entries of $zz^t$ have no common divisor. The degree assumption forces $A_4=0$. The exponential argument excludes any lower nonzero degree on the line. This proves the first assertion even at a null transfer.
\end{proof}

The distinction between the two cases is important. A rank count for the pencil alone at the null transfer A gives only four, which is attained by the Pfaffian. The low degree in the remaining vector $x$ excludes that endpoint.

\subsection{Isolating the walls}\label{sub-E4}

Now take three Jacobi frames $(x_i,y_i)$ related by planar rotations through $2\pi/3$, in either cyclic convention. Use $C=-1/2$, and set
\[
            a_i=(p-y_i)^2,\qquad b_i=(y_i-Cp)^2 .
\]
We work locally on the real open set with $\sg>0$ on which all six expressions are positive for all $p^2=\sg$, and the vectors $y_i$ are generic. An equality of polynomials there holds on the full complex quadric. Homogeneous degrees count all momentum coordinates. We use ordinary real determinations of powers and logarithms on the positive axis.

Call a term for one of these transfers admissible if it is a finite sum of
\begin{equation}\label{E-class}
                  (q^2)^\lambda (\log q^2)^d F(q,x_i,p)
\end{equation}
with $d$ a nonnegative integer, $F$ polynomial, of homogeneous degree at most two after including $2\lambda$ and ignoring the logarithm. Here $\lambda$ is real. In case A the polynomial at fixed $q$ has degree at most four in $p$ and the fourth-degree part has degree at most three in $x_i$. In case B the bound in $p$ is three. Scalar scale logarithms independent of the variables may be treated coefficient by coefficient. The polynomial restriction in the other variables matters. We do not allow arbitrary smooth coefficients on the outgoing sphere.

\begin{thm}\label{E-complete}
Suppose $\Wa T=0$. Suppose, up to incident harmonics of degrees zero through three, $T$ is the sum of admissible terms and a rational homogeneous expression $K$ of degree two. Suppose the only possible poles of $\Wa K$ are simple poles on the $a_i=0$ and that $a_i$ times this expression has polynomial restriction there, away from intersections. Then
\begin{equation}\label{E-res}
               T=K+\sum_i \frac{N_i}{a_i}+N_0 ,
\end{equation}
where $N_i$ are homogeneous polynomials of degree four and $N_0$ has degree at most two. The residue classes of $N_i$ modulo $a_i$ and the total answer are unique given $K$. In fact the degree-two homogeneity holds in the entire answer. If $K=0$ the conclusion is $T=0$.
\end{thm}

\begin{proof}
First apply the Ward operator and fix generic real $x,y$. The contribution from unspecified low harmonics is polynomial of incident degree at most four. If these terms are distributions, their coefficients are actually smooth on the open set by the recovery in Lemma~\ref{E-low}, since the specified terms are smooth there. Continue in $p$ on the complex sphere. Each transfer square is affine there and defines a distinct irreducible divisor: intersecting the sphere with its affine hyperplane gives a quadric of rank at least eight for generic data. Local branches can be carried into a punctured neighborhood of a generic point on any one divisor while leaving the others regular. For instance the complement of finitely many such sections is path connected, by perturbing paths off the real codimension-two sets.

By monodromy about that divisor, each group of noninteger powers with a common exponent modulo integers must have zero Ward image. To see this use the distinct eigenvalues of translation of the logarithm by $2\pi\ii$ on the finite collection of powers times logarithms. For the integer powers the positive log coefficients also have zero Ward image, starting with the largest log degree. Within each group strip the lowest power of $q^2$ and separate log degrees. The resulting identities are polynomial on the joint energy quadric by real density. The polynomial factors are still of the specified degrees at fixed $q$. Proposition~\ref{E-pencil} at generic nonnull $q$ removes each of these groups.

For the rational remainder, take each transfer separately. A highest negative power more singular than a simple A pole, or any B pole, has Ward-zero coefficient on its divisor. The complex continuation at fixed outgoing variables gives this identity also on the joint divisor. For clarity, in case A that divisor has equations $q^2=0,\ 2p\cdot q=x_i^2$. Away from $q=0$ it is an affine bundle in $p$ over the product of the punctured cone and $x_i$ space. In case B use $q^2=0,\ ((p-Cy_i)/s)^2=x_i^2$. Both are irreducible, generically reduced complete intersections. The loci $q=0$ have smaller dimension and give no extra components. The projections to outgoing variables are dominant with irreducible generic fibers as above. Thus an identity on the fibers over a real open set suffices, by polynomial division on a generic coordinate patch or density.

Apply Proposition~\ref{E-pencil} on the divisor to conclude that the coefficient itself vanishes. Dividing out one power of $q^2$ preserves the required bounds at the next step. In case A work where a chosen component of $q$ is nonzero and eliminate the corresponding $p$ variable by $2p\cdot q=x_i^2+q^2$. This does not increase the degree in the remaining $p$ variables. Only the part linear in those variables in the substitution can enter the fourth degree, so its $x_i$ bound is unchanged. Divide coefficientwise by $q^2$, allowing denominators in the chosen component of $q$ on this patch. In case B use the shifted incident coordinate in the proof of Proposition~\ref{E-pencil}, reducing the monic quadratic in one coordinate to degree one. The reduction preserves the total degree bound in the shifted incident variable, and the same coefficientwise division applies. These operations can be repeated at a generic point of the divisor.

Globally the remaining rational term at each wall is polynomial after multiplication by $a_i$ in case A, or without multiplication in case B. This follows by normality of the energy quadric since there are no other possible divisors in that term. Homogeneous components are preserved. All remaining numerators at a simple A pole below degree four vanish on it by the same pencil argument: cancellation with $\Wa K$ there could occur only in numerator degree four. Regular terms of total degree at most two are absorbed into the unknown low harmonics.

We now have $K+\sum N_i/a_i$ modulo those harmonics. Its Ward image has no pole by the equality with a low polynomial on each sphere, the same density argument, and the hypothesis on $\Wa K$. Thus the Ward image is polynomial of degree three. Proposition~\ref{E-div} proves \eqref{E-res}. For uniqueness apply Proposition~\ref{E-pencil} at each simple A pole to the difference: every homogeneous quartic numerator automatically obeys the required bounds. The residue differences are zero. The remaining polynomial is zero by Lemma~\ref{E-low}. This argument also removes the lower-degree components of $N_0$.
\end{proof}

A useful formulation of uniqueness is independent of how the measured terms were found. Any homogeneous rational Ward solution with the prescribed part $K$ up to simple A poles and polynomials agrees with the solution above. Indeed a rational difference with a collection of simple poles need not a priori split as a sum. For this formulation we require that the residue numerators be regular on each A divisor, including at the intersections. Equivalently they must admit polynomial representatives there, as in \eqref{E-res}. Simultaneous poles on intersecting divisors must be controlled before applying this formulation.

\clearpage
\setcounter{subsection}{0}\setcounter{theorem}{0}\setcounter{equation}{0}
\renewcommand{\thesubsection}{\arabic{subsection}}
\renewcommand{\theHsubsection}{F.\arabic{subsection}}
\renewcommand{\theHtheorem}{F.\arabic{theorem}}
\renewcommand{\theHequation}{F.\arabic{equation}}
\fancyhead[CO]{\small\itshape Five-graviton residues}
\phantomsection\label{supp-F}\hypertarget{support-F}{}
\addcontentsline{toc}{section}{F. Two binary interactions and the five-graviton residues}
\section*{Supplement F\\[3pt]Two binary interactions and the five-graviton residues}
\begin{abstract}
We give a reconstruction of a candidate for the full leading breakup amplitude from two binary matrix interactions. Apart from a specified class of individual transfer terms and low incident modes, the data needed are a single force acting on a splitting tail and a binary interaction followed by a virtual splitting. We prove a rational reconstruction theorem and compare its result with the two-derivative eleven-dimensional supergravity tree. The proof of rationality can be used without supergravity. Establishing the measurement hypotheses for matrix evolution is a separate analytic problem.
\end{abstract}

\subsection{What must be measured}\label{sub-F1}

Use the conventions of \noteref{I}, \noteref{E} and write $\sg=p^2=x_i^2+y_i^2$ for the scaled doubled energy, $p$ the incoming Jacobi momentum of a singleton against the mass-two cluster. In an ordered triple of unit particles $y_i$ is the Jacobi momentum of spectator $i$ and $x_i$ is the relative momentum of the remaining pair. Jacobi frames are related by simultaneous orthogonal transformations of coordinates and Clifford generators. Put
\[
   C=-1/2,\qquad s=\sqrt{1-C^2},\qquad
   w_i=(y_i-Cp)/s,\qquad t_i=(p-Cy_i)/s,\qquad X_i=x_i^2 .
\]
Then $p^2+w_i^2=t_i^2+y_i^2$ and $\{(p-y_j)^2:j\ne i\}=\{s^2(t_i\pm x_i)^2\}$. Let $U_i$ be the transformation on two Clifford copies from an ordered splitting and the incident relative, to the outgoing pair and spectator, by the orthogonal matrix
\[
               (w,p)\longmapsto(-Cw+sp,sw+Cp)=(t,y).
\]
Use the actual exterior action on two sets of eight modes, as in \noteref{I}. In particular a reversal of a coordinate acts by its parity $\Gamma$. The other choice of projectile assignment reverses $t$ and its generators. Reversing $w$ is immaterial to its even splitting tensor. Put
\[
     g_I=\frac{\sqrt{\omega} C_I}{9(2\pi)^{9/2}},\qquad
     g=g_{11},\qquad B_i=U_i(P(w_i)\otimes I),
         \qquad P(v)=\sqrt{9/8}\,(vv^t-v^2 I/9).
\]
Here $\omega=|S^8|$ and $C_I>0$ are the binary amplitudes of \noteref{K} in the phases there. Thus $B_i$ is a polynomial map into $\Sf\widehat\otimes\Sf$ on the two final systems. Inner contractions below, denoted by $^t$, are bilinear continuation of physical adjoints from real momentum. In particular $B_i$ uses no conjugation of the momentum.

Use full Lebesgue momentum measure. Projection on the final triple is by the graded permutation average. The incident channel is unequal. Amplitudes here are kernels after removal of $-2\pi\ii$ and the delta of the doubled energy, with the common center module suppressed, and with the overall dilation power removed. Use the following binary objects.
\begin{enumerate}
\item $\bW_I(u,v)$ is the Fourier kernel of the order-eleven normalized exterior force acting on the incident $v$ or by adjoint on the receiver $u$. We use both $I=11$ and $12$, and permit off-shell arguments. For $11$ it includes the parity projection
\[
        \bW_{11}(u,v)=\tfrac12\big(W_{11}(u,v)+W_{11}(u,-v)\Gamma\big),
\]
where $W_{11}$ is the unprojected kernel. For $12$ write $W_{12}=\bW_{12}$. Use rotation and reversal covariant local finite parts at the origin, retaining the differential order. We explain the allowed choices below.
\item In the unequal channel define the crossed contribution, at $u=y_i,v=p$, by
\begin{equation}\label{F-cross}
         \bE_{12}(y_i,p)
                   =-\frac{2g^2}{s^9}\,
                         \frac{(P(t_i)^t\otimes I)B_i}{w_i^2}.
\end{equation}
For equal unit particles set $\bE_{11}=0$.
\end{enumerate}
The first operator is the one in \noteref[, Section 3]{I}, with momentum degree at most four by \noteref{J}. The second is the orientation in which the outgoing binary wave is tested against the incident residual. Indeed the inner momenta in \noteref[, Section 4]{I} are $w_i,-t_i$ with the other sign convention for the resolved pair. The multiplier of $a$ is $-(\omega/9)P(w_i)/w_i^2$, that of $-\Delta a$ is $-(\omega/9)P(t_i)$. Use the two splitting factors $\sqrt2 C_{11}/\sqrt\omega$, the common negative sign from the deleted tube and Jacobian $s^{-9}$. This proves \eqref{F-cross} also off shell, where it matters which square is in the denominator.

Our measurement expression, in the output frame corresponding to each summand, is
\begin{align}
   \bM=\frac{g}{\sqrt3}\sum_{i=1}^3\bigg\{&
     \frac{P(x_i)}{X_i}\otimes
                 \big(\bW_{12}(y_i,p)+\bE_{12}(y_i,p)\big)\notag\\
     &-\frac{2}{s^9}\big(\bW_{11}(x_i,t_i)\otimes I\big)
                                     \frac{B_i}{w_i^2}\bigg\}. \label{F-measurement}
\end{align}
Every output is transported back to the common triple space. In particular there is no sum over incoherent probabilities.

\begin{thm}\label{F-main}
Assume the binary results of \noteref{K}, \noteref{I}, \noteref{J}. On positive real energy bands use an open set of generic outgoing data with nonzero pair momenta as in \hyperref[sub-E4]{\textup{[E, \S4]}}. Suppose a distribution $T$ satisfies the relative Ward identity and differs from \eqref{F-measurement} only by admissible single-transfer terms of \noteref{E} and incident harmonics of degrees zero through three. Then $T$ is unique and homogeneous rational of degree two. It has at most simple poles, only on
\[
        \sg=0,\qquad X_i=0,\qquad w_i^2=0,\qquad (p-y_i)^2=0 .
\]
Its residues in the variables $X_i$ and $w_i^2$, respectively, are
\begin{align}
      &\frac{g}{\sqrt3}P(x_i)\otimes G_{12}(y_i,p),\label{F-Xcut}\\
      &-\frac{2g}{\sqrt3\,s^9}\big(G_{11}(x_i,t_i)\otimes I\big)B_i .
                                                                    \label{F-Bcut}
\end{align}
Here $G_I$ denotes the \emph{full} binary kernel of \noteref[, Theorem 1]{I}, including spin. The simultaneous poles are those of tree graphs with disjoint paired legs, with the meaning made precise in the proof. This answer agrees with the supergravity tree in the same states and phases under the classical input in Section~\ref{F-tree}.
\end{thm}

The statement also applies locally to asymptotic expansions. If other powers or scale logarithms have only the single-transfer and low-mode possibilities, their Ward-compatible coefficients vanish by Theorem~\ref{E-complete} of Supplement~E. This uses the Ward equation coefficient by coefficient, after low-mode recovery. No statement here requires an amplitude to start out rational on the momentum sphere.

\subsection{What is determined by binary measurements}\label{sub-F2}

For $I=(a,b)$ with $a\le b$ let $c=a/b$, $N=a+b$, $\mu=ab/N$, $e=1+\delta_{ab}$. In this section use $u^2=v^2=S$ for the binary energy surface. By \noteref{I}, with $z=u\cdot v$,
\begin{align}
      G_I(u,v)&=-\frac{4\pi^4 N\mu^{5/2}}{e(2\pi)^9}
          \frac{(1+c)^2 S^3}
          {(2S-2z)((1+c^2)S+2cz)}\,
               \rho\big(\gamma(u/\sqrt S)\gamma(v/\sqrt S)\big).
                                                           \label{F-binary}
\end{align}
In particular at $S=0$ it has residue
\begin{equation}\label{F-scut}
                 g_I^2 P(u) P(v)^t .
\end{equation}
Indeed the rotation on the 44 multiplied by $S^4$ has leading tensor $(128/9)z^2 P(u)P(v)^t$ there, as in \noteref{E}. All other blocks vanish in this product. Thus the coefficient in the residue is
\[
        \frac{4\pi^4 N\mu^{5/2}}{e(2\pi)^9}
          \frac{32(1+c)^2}{9c}
       =\frac{3780\,N^2\mu^{3/2}\omega}{81\,e(2\pi)^9}
       =g_I^2 .
\]
This independently checks the magnitude of the cubic needed in the five-point formula.

\begin{lem}\label{F-replacement}
One may replace $\bW_I$ by a rational kernel $\bD_I$ in \eqref{F-measurement}, modulo the specified ambiguity. The unprojected $D_I$ has only a simple denominator $(u-v)^2$ with a homogeneous quartic polynomial numerator and is projected as for $W_I$. One can choose
\begin{equation}\label{F-direct}
      \bD_I+\bE_I=G_I-g_I^2 P(u)P(v)^t/S
                      \quad (u^2=v^2=S).
\end{equation}
\end{lem}
\begin{proof}
For clarity take homogeneous coefficient distributions in position with the usual finite parts. At momentum order $m$ a coefficient is of degree $m-11$ with finite angular content. The latter follows from rotation covariance into a finite-dimensional tensor space, by decomposing the orbit representation into spherical harmonics. A finite part is obtained by continuing in a factor $|Y|^\eta$ or subtracting Taylor polynomials at zero. Only derivatives of delta through order $2-m$ can occur in the standard local extension, and only for $m\le2$. For example integrating each angular Taylor coefficient in the unit ball gives a denominator $\eta+m-2+l$ at Taylor degree $l$. In Fourier variables a homogeneous term therefore has radial degree $2-m$ and finite harmonics in $q=u-v$, with a possible logarithm multiplying a polynomial. These facts follow from scaling the distribution and rotation covariance. Smoothness off zero follows by integration by parts after cutting away zero. Equivalently every term is a polynomial in $q$ times a power of $q^2$ with possible logarithm. Only a local polynomial of total momentum degree at most two may be changed in this convention. Moving derivatives from right to left or taking adjoints changes contact choices at most by such polynomials. Terms arising by a scale logarithm from the extension have the same contact bound. Thus take a homogeneous convention up to these logarithms, initially with local choices of total degree two.

For both elastic channels the weak calculation and full recovery of \noteref{I} imply that
\[
                    \bW_I+\bE_I-G_I
\]
on any fixed positive sphere is polynomial in the two directions. To see the point about both directions, the difference vanishes when the two fixed-frame orbital degrees are both at least three, before taking any spin traces. Contact terms are harmless in this assertion. A rotationally equivariant distribution with one of the two degrees at most two has only finitely many possibilities for the other: tensor a fixed harmonic with the finite spin spaces and use orthogonality of inequivalent irreducibles. The statement holds also if initially tested against smooth radial weights, since the explicit expressions are smooth in positive radius as distributions on the two spheres.

Continue this identity at fixed $S$ on the product of complex spheres. A generic point of $(u-v)^2=0$ is disjoint from the other denominator in \eqref{F-binary} and the pole in \eqref{F-cross}. The divisor is irreducible, as can be seen for fixed $v$ from the null cone in $v^\perp$ translated by $v$. In the projected case the opposite argument has its own distinct divisor. Monodromy thus removes the noninteger powers and positive logarithms in the unprojected $W_I$ on shell, just as in \noteref{E}. A rotation of the choice of finite harmonics is not needed. The integer terms have at most a simple pole, by the fixed-sphere identity. The same conclusions hold at all $S\ne0$ by joint homogeneity of the groups left after removing logarithms. In particular no separate $\log S$ term is needed, since the only logarithm in an unprojected term was $\log(q^2)$.

The rational part of the unprojected kernel on the full binary quadric now has only that one simple pole. At generic $S=0$ its original expression in powers of $q^2$ has no pole. The quadric $u^2=v^2$ is normal, so multiplication by $(u-v)^2$ gives a polynomial of degree four. Choose a polynomial lift of this numerator and project if necessary. The remaining difference with the right hand side of \eqref{F-direct}, accounting also for $\bE_I$, is regular on $S\ne0$ by the two-sphere identity. It is regular at the generic point of $S=0$ by \eqref{F-scut}. By normality this difference is polynomial of total degree two. Add it to the lifted kernel on the proper side of the identity. In the equal case a projected polynomial may be lifted by averaging, and rotation and reversal equivariance may be imposed throughout by averaging. This proves \eqref{F-direct}.

Off shell fix a nonzero real transfer $q=u-v$, using the reversed $v$ for the second projected term. In the mean momentum $z'=(u+v)/2$ the difference $W_I-D_I$ is polynomial of degree at most four. On shell its projection is polynomial of total degree at most two, by the preceding argument. In the projected case the same statement can be arranged before projection: the initial lift was of the unprojected on-shell rational part itself, and the final change was polynomial. Subtract this local discrepancy first. The remaining difference vanishes for $z'\cdot q=0$. Substitute $z'_\perp=z'-q(z'\cdot q)/q^2$ and expand the difference from its value there. Hence it is
\[
               (u^2-v^2)L_I(q,z')
\]
with $L_I$ polynomial of degree at most three in $z'$ and with the same power and logarithm type in $q$.

In the first line of \eqref{F-measurement}, $u^2-v^2=-X_i$. The polynomial discrepancy has incident degree at most two and the quotient after canceling $X_i$ gives an admissible A term. In the second line $u^2-v^2=-w_i^2$, canceling the other propagator. The transfer here is $\pm(p-y_j)/s$ for $j\ne i$. At fixed $p-y_j$, $z'$ is affine in $p,x_j$ while $w_i=\pm x_j-C(p-y_j)/s$ has \emph{no} $p$ dependence. Thus this quotient times $B_i$ has incident degree at most three in frame $j$ and is admissible. The polynomial discrepancy before cancellation is an admissible B term, since at fixed $w_i$, $t_i$ is affine in $p$, and $P(w_i)$ has no $p$ degree.

This proves the replacement, with all homogeneous degrees at most two, also for changes of local convention of lower total degree.
\end{proof}

\subsection{Rational completion}\label{sub-F3}

Let $K_0$ denote \eqref{F-measurement} with the two replacements. It already has the B residue \eqref{F-Bcut}. Indeed on $w_i^2=0$, $t_i^2=X_i$. The crossed term of \eqref{F-cross} combines with the direct equal-pair term as
\[
       \bD_{11}(x_i,t_i)
           +g^2 P(x_i)P(t_i)^t/X_i=G_{11}(x_i,t_i).
\]
This is the reason for the sign in \eqref{F-cross}. These B residues satisfy the Ward equation on their divisors. The incoming Clifford action is taken through $B_i$ to the pair and spectator action at $(t_i,y_i)$ because the missing term at $w_i$ kills $P(w_i)$. Intertwining by $G_{11}$ then suffices.

At $X_i=0$, equation \eqref{F-direct} misses a total-energy pole from \eqref{F-Xcut}. Add to $K_0$ the term
\begin{equation}\label{F-PX}
    \frac{g g_{12}^2}{\sqrt3\,\sg}
       \left(\sum_i\frac{P(x_i)\otimes P(y_i)}{X_i}\right) P(p)^t .
\end{equation}
This is invisible on the measured incident harmonics. It restores the exact X residue. That residue satisfies the Ward equation by the null line for $P(x_i)$ and the binary intertwining. The B residues are unchanged. At $\sg=0$ the sum in parentheses itself can require a correction. We determine this correction before using low-mode division, so as not to assume regularity at zero total energy.

Use $\Omega(x,y)$ of \hyperref[sub-E1]{\textup{[E, \S1]}}, viewed in any one of the three Jacobi frames. As a tensor it is independent of this choice. Indeed it generates the polynomial line on $\sg=0$ and has degree eight. Change of the two systems by $O(2)$ preserves the equations and gives a scalar character on such generators of least degree. The exterior action on eight pairs of modes is a genuine representation. Conjugation to the inverse by reflection forces the continuous character on rotations to be trivial. Reversal of one system gives its parity on that tensor factor and acts on the corresponding argument by minus, agreeing by the explicit formula for $\Omega$. Thus the character is trivial.

On $\sg=0$ form the difference
\begin{equation}\label{F-rest}
    -\frac{27}{512}\frac{\Omega(x,y)}{X_1 X_2 X_3}
                  -\sum_i\frac{P(x_i)\otimes P(y_i)}{X_i}.
\end{equation}
For $X_i=0$ there, $x_i^2=y_i^2=0$ and the product of the other two $X$'s is $-3(x_i\cdot y_i)^2/4$. The restriction of $\Omega$ is $(128/9)(x_i\cdot y_i)^2 P(x_i)\otimes P(y_i)$. Thus every residue in \eqref{F-rest} cancels. These divisors in the output quadric are distinct and irreducible, each a product of null cones. Consequently \eqref{F-rest} is polynomial there, of degree two. Lift it to a polynomial $L(x,y)$ of that degree and add $L$ inside the parentheses in \eqref{F-PX}. The resulting rational expression $K$ has the same measured part as $K_0$. Its residue at $\sg=0$ satisfies all Ward equations, by the two generators $\Omega(x,y)$ and $P(p)$.

Only the simple A poles remain possible in $\Wa K$. Their residue numerators are polynomial there. Here is a justification that includes the intersections. Each summand of $K$ has at most two simple denominators, and no product of two A denominators occurs. The only simultaneous pairs possible are
\[
 (a_i,w_j^2)\ (i\ne j),\qquad (a_i,X_i),\qquad
                      (w_i^2,X_i),\qquad (\sg,X_i),
\]
where $a_i=(p-y_i)^2$. On any one A divisor the other factors multiplying its elementary pole are $X_i$ and $w_j^2$ for $j\ne i$. To see regularity without assuming transversality of all intersections, use the global energy quadric. $\Wa K$ multiplied by $\prod_i a_i$ is polynomial by normality. On $a_i=0$, the residue computed from the elementary terms has possible poles only along $X_i=0$ or $w_j^2=0$. None of these has a common divisor there with any $a_l=0$, $l\ne i$. In fact in coordinates $q=p-y_i\ne0$, $q^2=0$, use independent $x_i$ and the affine parameter $p$ with $2p\cdot q=X_i$. The indicated possible poles are independent of the free $p$, since $w_j=\pm x_i-Cq/s$. In contrast each $a_l$ has a nonzero quadratic part on each such affine fiber, from $(1-C)p$. The omitted locus $q=0$ has codimension greater than one. This A divisor is normal by the same hypersurface tests in the free patch and the complete intersection criterion across $q=0$. Hence the residue is indeed polynomial.

The reconstruction theorem of \noteref{E} now gives $T=K+\sum_i N_i/a_i+N_0$ and all rationality and uniqueness claims. In particular the X and B residues and the complete residue in $\sg$ really do follow from the measurement, without a supergravity amplitude as input. A solution can be evaluated by polynomial linear algebra, for example by imposing the Ward equations after clearing the denominators in this last expression. Numerator representatives can be nonunique.

\step{Uniqueness under a tree comparison}
We also give a direct argument for comparing the solution with any rational Ward solution $T'$ of degree two having the same B and X residues and the disjoint tree denominator structure. No knowledge of its $\sg$ residue is needed. On $\sg=0$ the possible poles of $\sg(T'-K)$ are on the $X_i=0$ only, and their residues vanish by equality of the X residues. For this conclusion the same absence of shared divisors is needed. In the generic intersection $\sg=X_i=0$ the vector $p$ is independently null, while $x_i,y_i$ are independently null as well. Thus no other denominator vanishes identically there. This intersection is a reduced irreducible product of three cones. The $\sg$ divisor is normal, being the product of the incoming and outgoing cones. Its residue difference therefore is polynomial, homogeneous of degree four. It must be Ward zero. In the smallest nonzero degree of $p$ its coefficients would be sections of $\Omega$ of degree at most four, impossible. This removes the total-energy pole.

Only simple A poles are now possible, without pairwise A products. The preceding argument on the A divisor gives polynomial residues of degree four. Subtracting representatives divided by $a_i$ gives a polynomial by normality. Thus $T'$ lies in the same uniqueness class and equals $T$.

\subsection{Comparison with a covariant tree}\label{sub-F4}\label{F-tree}

Here the external classical input is the supersymmetric two-derivative Cremmer--Julia--Scherk theory \cite{CJS}, including invariance of its action, the gauge symmetries, and the massless supersymmetry representation on its free physical states. See also \cite[Section 3 and Appendix A]{H} for the action and transformations and \cite{M} for the light-cone supermultiplet and four-point discussion. We do not prove the invariance of the full classical action here. We spell out why its \emph{tree} has the properties needed above. There is no assumption of a quantum supergravity completion, of a covariant loop regularization, or of a gravity pole ansatz for the matrix Hamiltonian.

\step{Ward identities and local denominators}
At fixed nonzero external longitudinal momenta use a light-front basis of external states. The kinematical generators are proportional to $\sqrt{m}\,\theta$, the dynamical ones to $\gamma(K)\theta/\sqrt m$ on transverse momentum $K$ and plus momentum $m>0$. This follows from the massless algebra using the first sixteen generators as a full Clifford system. The remaining null combinations act trivially. The one-particle module has precisely the graviton 44, three-form 84 and gravitino 128. Orthogonal mass-weighted Jacobi transformations on the generators split off the common center module. In a frame of zero total transverse momentum its kinematic identity factor and the remaining Ward equations are exactly as above. These changes are the continuous lifts used in \noteref{I} with parity for reversal. They can equivalently be fixed by the exterior action on the eight modes per particle, which sends a particle interchange to the graded permutation and has no extra determinant character.

For a derivation of the tree Ward assertion, use generic complex momenta with every proper internal sum off the null cone. Introduce external free waves with distinct formal parameters, retaining multilinear coefficients in them, with the appropriate Grassmann signs. Take all but one external leg as input. Solve the classical Euler equations recursively through subsets of size $n-2$, leaving out the last field equation coefficient at size $n-1$ where the sum is on shell. The source at a step is conserved by the linear gauge identities, since lower equations are zero and the nonlinear terms in the Noether identities involve lower equations. The linear Hessian at nonnull momentum is invertible on this source space modulo linear gauge. Different choices at a step can be related by a gauge transformation starting at that order. In vielbein variables one fixes the antisymmetric frame by the algebraic local Lorentz gauge.

For specificity the inverses on conserved sources for a symmetric tensor and a three-form use the trace reversal with coefficient $1/(11-2)$ and the ordinary transverse potential inverse respectively, each divided by the squared momentum, up to conventions of the kinetic term. For a conserved vector-spinor source $J^\mu$ and kinetic operator $\gamma^{\mu\nu\rho}k_\nu$ in spacetime notation use
\[
     \psi^\mu=\frac{\gamma\cdot k}{k^2}
              \left(J^\mu-\frac{1}{11-2}\gamma^\mu\gamma\cdot J\right).
\]
It has zero gamma trace by conservation. Substitution using the Clifford relation verifies the equation. Thus one scalar pole per internal line suffices even if its plus momentum vanishes. At a null pole, contracted with conserved sources, these numerators give the physical polarization sums. Indeed take a complementary null vector and nine transverse directions. Components along the null momentum disappear against a conserved source, and the trace subtraction acts on the nine surviving transverse components. For the spinor the same computation leaves the gamma-traceless transverse projection and the free massless spinor numerator. This is the polarization pairing in the kinetic normalization.

Pair the last equation coefficient against the last free polarization. The linear term of the uncomputed field drops out. This gives the amputated tree by substitution, since successive substitutions enumerate the branches at the distinguished leg, with the factorials of the Taylor coefficients canceled by the input label assignments. Gauge changes beginning at positive order leave this pairing invariant by covariance of the equations and vanishing of lower coefficients. More explicitly for an infinitesimal symmetry $\delta\phi=F(\phi)$ the invariance identity differentiated with respect to the fields gives $\delta E=-(F')^\dagger E$ for the Euler expression, with the graded adjoint. For a constant supersymmetry parameter about flat space $F(0)=0$. Acting on a solved multilinear field changes the first-order inputs by their free variations. The resulting higher coefficients agree up to gauge with the recursion for those varied inputs, by the freedom just described. At the last order only the constant part of $F'$ survives against the Euler expression. Its adjoint gives the free transformation on the last leg. This proves the Ward identity. This argument uses invariance and the linear on-shell action, without requiring off-shell closure of the supersymmetry algebra.

At five legs each tree has at most two propagators, and a simultaneous pair separates disjoint pairs of external legs. For fixed external plus components a free polarization is polynomial in transverse momenta in a light-front basis. For tensors this follows by completing transverse vectors by their minus component. For spinors solve the massless Dirac equation using the nonzero plus momentum, with constant physical components after the usual square-root plus normalization. The gamma-traceless transverse constraints use constant matrices. Homogeneity of the tree in transverse momenta is two. To check this, scale all spacetime momenta by $t$ and then boost to restore their plus components, so the minus components scale by $t^2$. Light-front bases transform under this boost without little-group rotation. Each vertex with $f$ fermion fields has $2-f/2$ derivatives, including the terms from contorsion. A fermion propagator contributes degree $-1$ and a boson propagator $-2$, while an external spinor supplies $1/2$ before the boost. Using edges equal vertices minus one gives total two. Thus numerators may be taken polynomial of degree $2+2l$ for $l$ denominators. In the all-outgoing labeling the two incoming legs give $\sg$, an outgoing pair gives $X_i$, and the mixed pairs give $w_i^2$ and $(p-y_i)^2$, up to fixed nonzero factors. This proves the required tree denominator structure.

\step{States, residues and phases}
Use the coupling of \noteref[, Section 6]{I}, $16\pi G_{11}=(2\pi)^5$, and unit longitudinal circle radius. Let $\mathcal M_n$ be the relativistic labeled tree with the common momentum delta stripped and convention $+\ii\mathcal M_n$. For positive masses in a partition $\mathcal I$ of $N$ set
\[
                 J_{\mathcal I}=
           \left(\frac{\prod_{m\in\mathcal I}m}{N}\right)^{9/2}.
\]
This is the momentum Jacobian from orthonormal Jacobi variables to individual transverse momenta after removing total transverse momentum. Indeed rescale individual momenta by $\sqrt m$ and use the orthogonal change with center variable equal to the total divided by $\sqrt N$. In the present doubled-energy convention the stripped \emph{labeled} coefficient is
\begin{equation}\label{F-scale}
    -2\sqrt{J_{\mathcal I}J_{\mathcal F}}\,
     (2\pi)^{-9(n-2)/2}(2\pi)^{1-n/2}
                    \left(\prod_{\rm legs}(2m)^{-1/2}\right)\mathcal M_n .
\end{equation}
Here $-2$ accounts for the delta and the sign, the first $2\pi$ power for the transverse waves and the second for the normalized compact waves, as in \noteref{I}, \cite{HM}. To represent this between permutation-invariant full-cover wave functions divide also by the square roots of the two orders of permutations of equal masses. This follows by restriction to fundamental domains with the corresponding isometric normalization.

On a nonzero-plus cut with an intermediate positive mass $m$ oriented along propagation, let $\Delta$ be the available doubled energy minus the intermediate doubled kinetic energy, including spectators. Then the squared spacetime line momentum is $-m\Delta$. The relativistic residue rule in these conventions is multiplication of the two $\mathcal M$'s divided by this squared momentum, with polarization contraction. It follows by cutting the tree, using the physical numerators above and the mostly plus propagator $-\ii/(k^2-\ii0)$ between the two factors of $\ii$. The $-2$ and the internal pair of state factors in the product of \eqref{F-scale} give $-1/m$, so in these normalized coefficients the rule becomes multiplication divided by $\Delta$, with the ratio of the external to the two cut Jacobian factors. The powers of $2\pi$ already match.

For a unit relative binary channel the three-point splitting on its null cone has the form $g_I P(u)$ in the projected normalization, up to a phase. Indeed the common center acts by the identity, the relative Ward identity forces the null line, and the magnitude follows by cutting \eqref{F-binary} at $S=0$ using \eqref{F-scut}. The four-point normalization and spin in \eqref{F-binary} are the gravity ones by the computation in \noteref[, Section 6]{I}. In this cut $\Delta=S$, the Jacobian ratio is one and the projection factors are exactly those of the two external binary channels. The reversed cubic is the adjoint on real states continued bilinearly. Fix the phase of the mass-two state so the projected $2\to1+1$ coefficient is $+g P$. This is the only cubic phase used for the X and B comparison.

For the X cut the tree is the labeled elastic $12$ amplitude followed by the labeled $2\to1+1$ cubic. The Jacobian ratio is one since $J_{111}=J_{12}J_{11}$. The energy deficit is $\Delta=X_i$. Divide by $\sqrt6$ for the final triple, and use the labeled cubic $\sqrt2\,g P$. This gives \eqref{F-Xcut}. In the B cut the initial dimer emits spectator $i$, and the other constituent scatters with the incident singleton. The available deficit is now $-\!w_i^2$, since the intermediate state has doubled energy $p^2+w_i^2$. The Jacobian ratio is
\[
            \frac{\sqrt{J_{12}J_{111}}}{J_{11}^{3/2}}=s^{-9}.
\]
The labeled elastic kernel on two singletons is $2G_{11}$. With the same cubic and final normalization this gives \eqref{F-Bcut}, including the Jacobi spin mixing. Only nonzero-plus cuts were used in these identifications. No factorization assumption involving physical external states of zero plus momentum was made.

The covariant tree thus satisfies the comparison hypotheses and equals the unique answer of Theorem~\ref{F-main}. In its all-graviton sector it is the Einstein tree. Indeed every interaction involving a nonmetric propagating field has at least two such fields and they cannot form a tree with only external gravitons. This completes the comparison.

\step{Relation to partial measurements}
Qi \cite[Section 5 and Appendix F]{Qi} extracts a projected five-graviton interaction by the force on the escaping tail, including the two compatible mixed poles. Appendix F.5 exhibits freedom left by such angular data and ordinary residues. Our hypotheses are different. We need a bound on the entire unmeasured interaction at each transfer and the virtual binary summand of \eqref{F-measurement}. The spin equations then exclude further complex denominators. The proof above is not an inference from a projected double-pole calculation alone.

\par\bigskip\Needspace{19\baselineskip}
\phantomsection\end{document}